\documentclass[11pt]{article}
\usepackage{publication_style}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\allowdisplaybreaks

\newcommand{\abs}[1]{\lvert#1\rvert}

\hypersetup{pdftitle={The Minimum Size of Counterexamples to Particle-Number Convexity for Riesz Interactions},pdfauthor={Kerem Kat}}
\title{The Minimum Size of Counterexamples to Particle-Number Convexity for Riesz Interactions}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For particles on finitely many sites, the constant pair interaction gives
a ground-state energy that is strictly convex in particle number for every
choice of site energies. With Riesz repulsion $d^{-s}$, convexity can fail
even in the plane for every $s>0$. How many sites does this require?
We determine how the geometry constrains the minimum as $s$ tends to zero.
In arbitrary metrics the exact minimum is
$2(\lfloor(1-2^{-s})^{-1}\rfloor+1)$ for $0<s\leq0.0705$.
With Euclidean dimension unrestricted, the minimum lies between
$c s^{-2}/(\log\log(1/s))^2$ and $4s^{-2}+2s^{-1}+4$.
In the plane we prove a lower bound of $c s^{-3}/\log^2(1/s)$
and an upper bound of $\exp(C/s)$. In particular the minimum in
the plane exceeds the unrestricted Euclidean minimum by a factor
tending to infinity. The lower bounds allow arbitrarily small
distances. The planar proof combines a comparison at fixed exterior
occupations with a compactly supported kernel and a logarithmic
potential estimate on annuli.
\end{abstract}

\tableofcontents

\section{The cost of restricting the geometry}
A constant repulsion between particles gives a simple reason for
convexity. Each new particle interacts with one more neighbor than
the previous particle did. Can an arbitrarily small positive Riesz
exponent reverse this inequality, even if the sites lie in a plane?

Let $X$ be a set of $n$ distinct points in a metric space. For $s\geq0$
and site energies $v_i\in\mathbb R$ define
\[
 E_k(v)=\min_{\substack{I\subseteq X\\ |I|=k}}
 \left(\sum_{i\in I}v_i+\sum_{\{i,j\}\subseteq I}d(i,j)^{-s}\right),
 \qquad 0\leq k\leq n .
\]
For $1\leq k<n$ write
\[
 \Delta_k(v)=E_{k-1}(v)+E_{k+1}(v)-2E_k(v).
\]
At $s=0$, ordering the site energies as $v_{(1)}\leq\cdots\leq v_{(n)}$
gives
\[
 E_k(v)=\binom{k}{2}+\sum_{j=1}^k v_{(j)},\qquad
 \Delta_k(v)=1+v_{(k+1)}-v_{(k)}\geq1.
\]
For a fixed configuration the gap survives small positive $s$ uniformly
in $v$, since the change in each minimum is bounded by the sum of
$|d(i,j)^{-s}-1|$ over all pairs. This estimate gives no uniform control
when distances range over many scales. Even at diameter one, two sites
at distance $e^{-1/s}$ have interaction $e$.

For $s>0$ a failure means $\Delta_k(v)<0$ for some $k$ and $v$.
Let $K_{\min}^{\rm metric}(s)$,
$K_{\min}^{\rm E}(s)$ and $K_{\min}^{(2)}(s)$ be the least $n$
giving a failure in arbitrary metrics, in Euclidean spaces of
unrestricted dimension, and in the Euclidean plane, respectively.
The minimum of the empty set is infinity. All logarithms without
a base are natural. We write $A\lesssim B$ for $A\leq CB$ with
an absolute constant in the stated range.

For the Coulomb exponent $s=1$, the planar example of
Di Marino, Lewin and Nenna \cite[Section~4.3]{DMLN2024} and the
five-site theorem of He \cite[Theorem~1]{He2026} give
$K_{\min}^{(2)}(1)=K_{\min}^{\rm E}(1)=6$.
In one dimension the ordered comparison of Di Marino, Lewin and Nenna
\cite[Theorem~5.1]{DMLN2025} for convex decreasing costs gives
convexity at every exponent. In the plane the alternating construction
of Goel \cite[Section~3]{Goel2026} at the Coulomb exponent suggests a way
to exploit two spatial directions. The two-row construction in
\cite[Theorem~10.9]{cuts} gives finiteness at each positive exponent. We ask how
quickly this finite minimum diverges. In arbitrary metrics we find
every transition for sufficiently small $s$. In Euclidean space we
obtain different orders of growth according to whether the dimension
may increase or is fixed at two.

\begin{theorem}[Three geometries]\label{thm:rates}
For $0<s\leq0.0705$,
\[
 K_{\min}^{\rm metric}(s)
 =2\left(\left\lfloor\frac1{1-2^{-s}}\right\rfloor+1\right)
 =\frac{2}{s\log2}+O(1).
\]
There are absolute constants $c,C>0$ such that for all sufficiently
small $s>0$,
\begin{align*}
 \frac{c s^{-2}}{(\log\log(1/s))^2}
 &\leq K_{\min}^{\rm E}(s)
 \leq 2\left\lfloor\frac2{s^2}+\frac1s\right\rfloor+4,\\
 \frac{c s^{-3}}{\log^2(1/s)}
 &\leq K_{\min}^{(2)}(s)\leq \exp(C/s).
\end{align*}
\end{theorem}

\begin{corollary}[Separation of the three geometries]\label{cor:separation}
As $s\downarrow0$,
\[
 K_{\min}^{\rm metric}=o(K_{\min}^{\rm E}),\qquad
 K_{\min}^{\rm E}=o(K_{\min}^{(2)}).
\]
The logarithmic growth exponent $\log K_{\min}/\log(1/s)$ tends to
one in metrics and two in unrestricted Euclidean dimension. Its
lower limit in the plane is at least three.
\end{corollary}
\begin{proof}
Divide consecutive bounds in \cref{thm:rates}. The ratios of the
larger minimum to the smaller are bounded below by constant multiples
of $1/(s(\log\log(1/s))^2)$ and $1/(s\log^2(1/s))$, respectively.
Taking logarithms gives the assertions about exponents.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Minimum size as $s\downarrow0$, with no bound on the ratio
of extreme distances. The metric entries give the common leading
term. The exact rounding rule is in \cref{thm:rates}.}
\begin{tabular}{@{}lll@{}}
\toprule
Geometry & Lower bound & Upper bound\\
\midrule
Arbitrary metric & \multicolumn{2}{c}{$2/(s\log 2)+O(1)$}\\
Euclidean, unrestricted dimension & $c s^{-2}/(\log\log(1/s))^2$ & $4s^{-2}+O(s^{-1})$\\
Plane & $c s^{-3}/\log^2(1/s)$ & $\exp(C/s)$\\
Line & \multicolumn{2}{c}{No finite failure}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{How geometry enters the estimates}
The lower bounds in \cref{thm:rates} use successively stronger
geometric constraints. Each upper bound comes from a construction.
The comparison of the two bounds in each geometry gives
\cref{cor:separation}.

\begin{center}
\small
\begin{tabular}{@{}p{0.26\linewidth}p{0.38\linewidth}p{0.28\linewidth}@{}}
\toprule
Result & Key step & Proof\\
\midrule
Metric minimum & Compare balls at two centers & \cref{cor:metric-order}\\
Euclidean upper bound & Fit two orthogonal simplices & \cref{cor:euclidean-size}\\
Euclidean lower bound & Descend through nested positive cells & \cref{thm:poisson-descent}\\
Planar upper bound & Perturb an alternating circle & \cref{thm:circular-backbone}\\
Planar lower bound & Count charge on annuli near a maximum & \cref{thm:plane}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{From particles to cuts.}
The reduction in \cref{thm:cut-criterion} turns failure into a
comparison between cuts with sign sums two and zero. Think of the signs
as unit charges. A failure on a smallest configuration means that a
charge-two cut beats every balanced cut. Reversing the signs in a set
of charge one would balance the cut, so every such reversal must lose
weight. Each lower bound finds a way to contradict this requirement.

\paragraph{Constructions and the metric scale.}
The complete bipartite graph metric separates the two competing effects.
There is one extra edge in a bisection, but it costs a fraction
$1-2^{-s}$ of the weight of each edge forced inside a part.
The number of such edges is proportional to the size of the system.
Their loss first outweighs the extra edge at a size of order $1/s$.
Section~3 proves the converse for small exponents by reversing a
metric ball. A nearest-pair matching leaves two positive sites.
Comparing the errors at both centers resolves the endpoint where a
single comparison can give a tie.

Euclidean distances constrain the two parts more tightly. In
Section~2 orthogonal simplices keep all cross distances equal while
varying the two internal distances. The radii must fit together,
and the linear terms in the expansion of the two squared radii
nearly cancel. The quadratic term leads to a size of order $s^{-2}$.
The plane cannot accommodate these large simplices. Instead we
perturb an alternating circle near two exterior sites. We also show
why alternation with a bounded number of exceptions forces an
exponential cost.

\paragraph{Cancellation in Euclidean space.}
To handle small distances, Sections~4 and~5 write the interaction as
an integral of Gaussian kernels over logarithmic scales. At each
scale the signed energy is a squared norm. A tight cluster of odd
size carries at least one unit of absolute charge, even if its signs
cancel as much as possible. Subtracting this unavoidable contribution
leaves an excess whose integral we can bound by comparison with a
random balanced cut.

A useful center for a ball reversal must work across many scales.
Follow a positive cluster as it splits. When it has only one positive
descendant, the potential along that path is forced to increase in
a certain range. Where several choices occur, the integral estimate
bounds the possible loss. The first construction pays for a whole
interval of length comparable to $\log(1/s)$ at each choice.
Section~5 uses nested random partitions to make most choices on
intervals of length comparable to $\log\log(1/s)$. This is where the
two Euclidean estimates differ.

\paragraph{The planar gain.}
In Section~6 we keep the exterior occupations fixed while rebalancing
small clusters. A compactly supported kernel makes separated components
exactly orthogonal and bounds the integrated excess by $O(n)$.
Near a maximum of a smoothed Riesz potential the local comparison
then excludes small positive components. The remaining positive
charge is concentrated enough that its integer value matters.
An annular comparison forces the maximum to grow faster than is
consistent with the contribution of one isolated site at small scales.
This extra restriction yields the planar lower bound.

\section{Cuts and constructions}
Write $w_{ij}=d(i,j)^{-s}$. For a subset $R$ of a subsystem $U$ put
\[
 \operatorname{cut}_U(R)=\sum_{i\in R,\ j\in U\setminus R} w_{ij},
 \qquad M_k(U)=\max_{|R|=k,\ R\subseteq U}\operatorname{cut}_U(R).
\]
We omit $U$ when it is the entire system.
\begin{lemma}[Hereditary cut criterion]\label{thm:cut-criterion}
For every potential and every $1\leq k<n$,
\begin{equation}\label{eq:cut-lower}
 \Delta_k(v)\geq
 \min_{\substack{1\leq m\leq\min(k,n-k)\\ U\subseteq X,\ |U|=2m}}
       \bigl(M_m(U)-M_{m-1}(U)\bigr).
\end{equation}
Failure is possible precisely when some subsystem $U$ of size $2m$
satisfies $M_{m-1}(U)>M_m(U)$. A smallest failure thus has even
size and violates this comparison on the whole set.
\end{lemma}
\begin{proof}
Choose minimizers at $k-1$ and $k+1$. On their symmetric difference
$U$ of size $2m$ the first occupies a set $R$ of size $m-1$.
There are $k-m$ common sites and $n-k-m$ unused sites, so $m$ lies
in the displayed range. Keep the common sites and divide $U$ by
a maximum bisection. The total occupation at each site stays fixed.
Thus the site energies and interactions with the common sites cancel
in the comparison. The sum of the two new energies is
\[
 E_{k-1}(v)+E_{k+1}(v)+\operatorname{cut}_U(R)-M_m(U)\geq2E_k(v).
\]
Since $\operatorname{cut}_U(R)\leq M_{m-1}(U)$, this proves
\eqref{eq:cut-lower}. Conversely on $U$ choose the self-dual potential
$v_i=-\frac12\sum_{j\in U\setminus\{i\}}w_{ij}$.
The energy of any subset then equals minus half its cut. Complement
symmetry gives the failure at $m$. A sufficiently high cost on
exterior sites preserves the three relevant minima.
\end{proof}

Represent a cut by signs $\epsilon_i=\pm1$ and call their sum its
charge. Reversing all signs preserves the cut. For a subset $B$,
reversing just its signs gains
$\sum_{i\in B,j\notin B}\epsilon_i\epsilon_j w_{ij}$.
The signed energy $F=\sum_{i<j}\epsilon_i\epsilon_jw_{ij}$ is the
total edge weight minus twice the cut. We call a cut central when
its absolute charge is $n\bmod 2$. If the cut gains $G$, the signed
energy decreases by $2G$, and the quadratic form counting both
orientations decreases by $4G$. This explains the factor four in
the later estimates. The cut reduction, simplex bound and basic
ball comparison also occur in \cite[Theorems~3.1 and~9.1, Corollary~9.5]{cuts}.
We give the arguments
needed here with this normalization.

\subsection{Bipartite metrics and orthogonal simplices}
The constructions below use the same imbalance in three different
geometries. In \cref{fig:constructions} the smaller class has two
fewer sites than the larger class.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/public/figures/riesz_constructions.png}
\caption{From left to right, the graph metric on $K_{2,4}$, a segment
and a regular tetrahedron in orthogonal subspaces (projected), and
alternating sites with two exterior sites. Blue circles and orange
diamonds indicate opposite signs. The diagrams show the partitions
used in Section~2 at illustrative sizes. The estimates on size and
spacing are required for failure.}\label{fig:constructions}
\end{figure}

For unit-edge graph distance on $K_{m-1,m+1}$, the two parts
give $M_{m-1}=m^2-1$. Indeed all weights are at most one.
A bisection with $j$ vertices of the smaller part on its first
side cuts $j(j+1)+(m-1-j)(m-j)$ unit edges. This convex quadratic
is greatest at $j=0,m-1$. The other cut edges have weight $2^{-s}$,
so $M_m=m(m-1+2^{-s})$. Thus failure occurs whenever
$m>(1-2^{-s})^{-1}$.

\begin{proposition}[Orthogonal simplex bound]\label{cor:euclidean-size}
For every $s>0$, $K_{\min}^{\rm E}(s)\leq
2\lfloor2/s^2+1/s\rfloor+4$.
\end{proposition}
\begin{proof}
Set $r=2/s$, $R=r(r+1)/2$, $m=\lfloor R\rfloor+2$ and
$\alpha=(m-2)/(2m-2)$, $\lambda=m/(2m+2)$. Put
$H_m(r)=\alpha(1+1/m)^{-r}+\lambda(1-1/m)^{-r}$.

Put $x=1/m$. Since $\alpha\leq\lambda$ and
$\alpha+\lambda\leq m/(m+1)$,
\[
 H_m(r)\leq \frac{m}{m+1}(1-x^2)^{-r/2}
                      \cosh(r\operatorname{arctanh} x).
\]
Use $\log\cosh z\leq z^2/2$ and
$\operatorname{arctanh} x\leq x/\sqrt{1-x^2}$, both by differentiation.
Together with $-\log(1-x^2)\leq x^2/(1-x^2)$ this gives
\[
 \log H_m(r)\leq-\frac1{m+1}+\frac{R}{m^2-1}<0
 \qquad\text{if }m>R+1 .
\]
By continuity there is a $u\in(1/m,1)$ for which
$\alpha(1+u)^{-r}+\lambda(1-u)^{-r}=1$.
Take regular simplices of sizes $m-1,m+1$ with a common centroid
in orthogonal subspaces, of side lengths $(1+u)^{-1/s}$ and
$(1-u)^{-1/s}$. A singleton is the centroid itself.
The sum of their squared radii is one, so all cross weights are one.
If a bisection switches $j$ vertices of the first simplex and $j+1$
of the second, it cuts $j(m-1-j)$ edges within the first and
$j(m-1-j)+m$ within the second. Its gain over the original cut
is $1-mu<0$.
\end{proof}

\subsection{An exponential planar bound from a circular backbone}
\label{sec:circular-backbone}

\begin{theorem}[Circular construction]\label{thm:circular-backbone}
There is an absolute $C$ such that
$K_{\min}^{(2)}(s)\leq\exp(C/s)$ for all sufficiently small $s>0$.
\end{theorem}

\begin{proof}
Fix a small absolute $0<H<1/4$ to be chosen below. Let $s\downarrow0$
and put
\[
 h=H^{-1/s},\qquad A=2\lfloor h^2/2\rfloor,\qquad
 b=8\lceil h^3/8\rceil,\qquad R=b/(2\pi).
\]
Here constants in inequalities below are absolute, with $s$ sufficiently
small depending on $H$. All $o(s)$ errors are uniform in the signs
for fixed $H$. Place $b$ backbone sites around the circle
of radius $R$, initially at arc coordinates $i\in\mathbb Z/b\mathbb Z$.
Place two satellites at radius $R+h$ in the directions of the centers
$t=0,b/2$. For each center move every odd backbone site at arc
distance at most $A$ from it half a unit of arc farther from that
center. Call the resulting arc coordinates $x_i$, lifted periodically
with $x_{i+b}=x_i+b$. Write $\sigma_i$ for the signs on the
circle and $\tau_1,\tau_2$ for the satellite signs. The reference
word has $\sigma_i=(-1)^i$ and $\tau_1=\tau_2=-1$.
Write $F^0$ for its signed energy and $W$ for the number of cyclic
adjacent pairs on the circle with equal signs.

\paragraph{Cost on the circle.}
Denote the backbone excess by $B$. For $u>0$ put
\[
 \psi(u)=
 \begin{cases}
 (2R\sin(u/(2R)))^{-s}-(2R)^{-s},&u<b/2,\\
 0,&u\geq b/2 .
 \end{cases}
\]
This function is convex by composition on the first interval and
its left derivative vanishes at $b/2$. The circular weight for an
unordered pair is $(2R)^{-s}$ plus the values of $\psi$ on its two
directed arc lengths. The constant term gives nonnegative excess
because the reference is balanced. Apply the following interval
decomposition to the periodic lift, using $\psi(x_j-x_i)$ for $i<j$
and summing interval starts over one period. Put $w_{ij}'=\psi(x_j-x_i)$ and
$C_{ij}=w_{ij}'-w_{i-1,j}'-w_{i,j+1}'+w_{i-1,j+1}'$.
This is the integral of $\psi''$ over the two exterior gaps,
evaluated at $x_j-x_i$ plus both integration variables. It is
nonnegative, since the derivative is continuous at the cutoff.
The interval $[i,j]$ contributes
$C_{ij}((\sum_{k=i}^j\sigma_k)^2-((j-i+1)\bmod 2))/2$ to the excess.
This is nonnegative by parity. Indeed, each directed
pair receives its weight by telescoping over all containing intervals
in the lift. The sum is finite for a fixed pair since $\psi$ vanishes
beyond a semicircle, and no contributing interval repeats a vertex.

Write $S_{a,r}=\sum_{i=a}^{a+r-1}\sigma_i$ for a cyclic window and
$J=\{r:2\leq r\leq\sqrt h,\ r\text{ even}\}$. For $r\in J$ the
interval coefficient is at least $c s r^{-2-s}$ with an absolute
$c>0$. In the double integral for the coefficient, restrict both gap
variables to $[0,1/2]$. The argument $u$ then satisfies
$u\leq2r<b/4$, and differentiating the chord gives
$\psi''(u)\geq s(s+1)u^{-s-2}\cos^2(u/(2R))$.
Discarding other nonnegative terms and using $S^2\geq |S|$ for
integers gives, for absolute $c_1,c_2>0$,
\begin{equation}\label{eq:circular-window}
 B\geq c_1 s\sum_{r\in J}r^{-2-s}\sum_a |S_{a,r}|,
 \qquad B\geq c_2 s W .
\end{equation}
The second estimate uses $r=2$. Also
$s\sum_{r\in J}r^{-1-s}\to(1-\sqrt H)/2\geq1/4$
by integral comparison.

\paragraph{Field before the half-unit shifts.}
At either satellite the unshifted kernel is
\[
 f(u)=\left(h^2+4R(R+h)\sin^2(u/(2R))\right)^{-s/2}.
\]
Its maximum is $H$, and $\sup |f'|+\operatorname{Var}_{\rm tot}(f')
\leq C_1sH/h$ on a period, where $\operatorname{Var}_{\rm tot}$
denotes total variation. Indeed on a half-period put
$y=2\sqrt{R(R+h)}\sin(u/(2R))$. Then
$-f'=s y' y(h^2+y^2)^{-1-s/2}$, where $y'$ decreases from at most
two to zero and the remaining factor after $s y'$ is unimodal and
bounded by $H/h$. Reflection gives the other half.

Write $f_i=f(i-t)$. For any $r\in J$,
\[
 \sum_i\sigma_i f_i
 =\frac1r\sum_a S_{a,r}f_a+
 \sum_i\sigma_i\left(f_i-\frac1r\sum_{j=0}^{r-1}f_{i-j}\right).
\]
The bracket has supremum and total variation at most $C_1rsH/h$,
up to an absolute factor, by integrating translates of $f'$ over
lengths at most $r$. On a linear ordering of one period each partial
sum of the signs is bounded by $W+1$, by splitting into alternating
runs. Summation by parts therefore bounds the last sum by
$O((W+1)rsH/h)$. Average the absolute value bounds with weights
proportional to $s r^{-1-s}$ and apply \eqref{eq:circular-window}.
This gives
\[
 \left|\sum_i\sigma_i f_i\right|
 \leq C_2 H B+O((W+1)sH/\sqrt h)
 \leq C_3 H B+o(s).
\]
For the reference word $B=0$. Hence the unshifted fields cost at
most $2C_3 H B+o(s)$ in the comparison with the reference.

\paragraph{Gain from the shifts.}
For an odd site at distance $u\leq A$ from center $t$, its weight
to the corresponding satellite drops by
$d_i=f(u)-f(u+1/2)>0$. The reference had equal signs on the pair.
Thus the shift contributes $2d_i$ to the excess if the signs now
disagree and zero otherwise. Call the sum of these contributions $P$.
For each center the sum of all its $d_i$ is
\[
 \frac12\bigl(H-f(A)\bigr)+O(sH/h)\geq H/4 .
\]
Indeed on each length-two interval on either side we integrate
$-f'$ on a half-unit subinterval. Its integral differs from one
quarter of the full integral by at most half the oscillation there,
and $f(A)\to H^2$. The shifts change the weights to the opposite
satellite by a total $O(A s b^{-s-1})=o(s)$ since the relevant
distances are comparable to $b$. For sufficiently small fixed $H$,
the entire excess therefore satisfies
\begin{equation}\label{eq:circular-total}
 F-F^0\geq B/2+P-o(s)-4H^3\mathbf1_{\{\tau_1\ne\tau_2\}},
\end{equation}
since $(2(R+h))^{-s}\to H^3$.

\paragraph{Separation of opposite phases.}
For equal satellite signs, $W\geq1$ costs at least $c_2 s$ on the
backbone. With $W=0$ either the word is the reference up to sign,
or all the shifted sites disagree with their satellites and $P\geq H$.
For opposite satellite signs we show that either $P\geq H/4$ or
$B$ is bounded below by an absolute positive constant. The latter
is immediate for $W\geq1/s$. Otherwise, if $P<H/4$, at each center
the agreeing odd sites carry total drop at least $H/8$. Those within
$\lceil\sqrt h\rceil$ indices of any wall carry only
$O(W\sqrt h\,sH/h)=o(H)$ since each $d_i\leq C_1sH/h$.
Thus there are two alternating intervals of length at least $\sqrt h$
with opposite phases, each containing an agreeing odd site.

For each $r\in J$, take $r$ consecutive indices in each interval,
choosing disjoint intervals within one period of the integer lift.
Follow increasing paths with steps of size $r$ between them.
Each of the $r$
residue classes modulo $r$ in this lift then connects two opposite
signs because $r$ is even. Each such path has a step on which the
sign changes. Consequently
\[
 2\sum_a|S_{a,r}|\geq
 \sum_a|S_{a+1,r}-S_{a,r}|=\sum_a|\sigma_{a+r}-\sigma_a|\geq2r .
\]
Equation \eqref{eq:circular-window} now gives the claimed absolute
lower bound. Taking $H$ sufficiently small in \eqref{eq:circular-total}
excludes all opposite-sign competitors. The only minima are again
complementary, with counts $b/2$ and $b/2+2$, proving the theorem.
\end{proof}

\subsection{A lower bound for alternating configurations}
\begin{theorem}[Alternation with exceptions]\label{thm:alternating-backbone-growth}
Let $X$ consist of $n\geq2$ distinct Euclidean sites in any dimension
with signs $\epsilon_x\in\{-1,1\}$, weights $\abs{x-y}^{-s}$ for $s>0$,
and charge $Q(X)\geq2$, where $Q(E)=\sum_{x\in E}\epsilon_x$.
Suppose that after deleting $\ell$ exceptional sites the remaining
sites alternate in order along a line or cyclically on a circle.
If reversing the signs of any set of charge one cannot improve the
cut, then
\[
  1100(\ell+1)^2s\log n\geq1 .
\]
There are no restrictions on the spacings or on the locations and
signs of the exceptional sites.

\end{theorem}

\begin{proof}
Call the remaining sites the backbone. Put $r_i=\operatorname{diam}(X)n^{-3i}$
for $i\geq0$. Let $\mathcal P_i$ be the components obtained by joining
all sites at distance at most $r_i$. These partitions refine one
another, starting with $X$ and eventually reaching singletons. Each
component has diameter at most $nr_i$ and distance greater than $r_i$
from its complement.

A component $E$ containing $b$ exceptional sites meets the backbone
in at most $b+1$ intervals, understood cyclically on a circle.
Indeed, in the graph on the backbone alone, an edge connects all
intervening sites to its endpoints, taking the shorter arc on a circle.
Thus each component there is an interval. A ball about one exceptional
site meets the backbone in an interval, possibly empty or full.
Consequently, when $b>0$, all backbone components attached to the same
exceptional site form one interval, and every backbone component in
$E$ has such an attachment. We can therefore partition $E$ into at
most $2b+1$ pieces, each a backbone interval or an exceptional singleton.
In particular $\abs{Q(E)}\leq2b+1$.

Start at $D_0=X$. From $D_i\in\mathcal P_i$ with $Q(D_i)\geq2$,
inspect both $\mathcal P_{i+1}$ and $\mathcal P_{i+2}$ inside $D_i$.
If either contains a component $C\subseteq D_i$ of charge one, stop
and put $j=i$. Otherwise take any positive child $D_{i+1}$ of $D_i$
in $\mathcal P_{i+1}$. Its charge is at least two, and this procedure
must stop by the singleton stage. We estimate the cut gain
\[
  \sum_{x\in C,\ y\notin C}\epsilon_x\epsilon_y\abs{x-y}^{-s}
\]
from reversing $C$. Write $r_*=r_{j+2}$ and $w_*=r_*^{-s}$.

For $i<j$ call the children $E$ of $D_i$ other than $D_{i+1}$
discarded. A discarded $E$ without exceptions has charge $-1$ or
zero. If neutral, every child of $E$ in $\mathcal P_{i+2}$ is also
neutral. Indeed each has charge at most one, the inspection ruled
out charge one, and their sum is zero. Such a child has diameter at
most $nr_{i+2}=n^{-2}r_{i+1}$ and distance greater than $r_{i+1}$
from $C$. Replacing it by a representative annihilates its contribution,
at cost at most $sn^{-2}w_*$ per pair by the mean value theorem.
The total error for these discarded components is at most $sw_*$.

The discarded components containing exceptions are disjoint, so
together they have at most $3\ell$ pieces and the sum of their
absolute charges is at most $3\ell$. By charge conservation the number
of exception-free discarded components of charge $-1$ is at most
$Q(D_j)+3\ell\leq5\ell+1$. Thus the remaining discarded components
use at most $8\ell+1$ pieces. Also $D_j\setminus C$ uses at most
$3\ell+2$ pieces, since removing the at most $\ell+1$ backbone
intervals of $C$ creates at most that many additional intervals.

Replace the weights between $C$ and each discarded component at
step $i$ by $r_{i+1}^{-s}$, and those between $C$ and $D_j\setminus C$
by $w_*$. In either case the distances lie between the corresponding
scale and $n^7$ times that scale, using $nr_j=n^7r_*$ in the last
step. The errors in individual weights lie in $[-\omega,0]$, where
$\omega=7s(\log n)w_*$. For each pair of pieces the signed error
is at most $7\omega$ in absolute value. To see this for two backbone
intervals, order them consecutively, cutting the circle in a gap
between them if needed. The weight as a function of positive ordered
separation $t$ is convex, being $t^{-s}$ on the line and
$(2R\sin(t/(2R)))^{-s}$ for $0<t<2\pi R$ on a circle of radius $R$.
Hence the mixed first differences of the error matrix all have the
same sign. Their absolute sum is at most $2\omega$ by telescoping
to the four corners. Each row or column has variation at most
$2\omega$ by convexity. Summation by parts in both indices, using
partial sign sums of absolute value at most one, now costs at most
$\omega$ at the final corner, $2\omega$ on each final edge and
$2\omega$ for the mixed differences. For an exceptional singleton
against an interval, distance has at most two turning points along
the interval, so one summation by parts costs at most $4\omega$.
Two singletons cost at most $\omega$.

With $C$ using at most $2\ell+1$ pieces, the total error including
the neutral components is bounded by
\[
 sw_*+7\omega(2\ell+1)(11\ell+3)
 \leq1100(\ell+1)^2s(\log n)w_* .
\]
Put $a_i=Q(D_i)-1\geq1$ and write $v_i=r_{i+1}^{-s}$ for $i<j$,
$v_j=w_*$ and $v_{-1}=0$. The gain with the replaced weights is
\[
  \sum_{i<j}(a_i-a_{i+1})v_i+a_jv_j
  =\sum_{i=0}^j a_i(v_i-v_{i-1})\geq w_* ,
\]
since the $v_i$ increase. The claimed inequality follows.
\end{proof}

In particular, for a word of charge two the reversal gives a
bisection. With two arbitrary exceptional sites the least size for
which such a word can beat every bisection is therefore
$\exp(\Theta(1/s))$ as $s\downarrow0$, by the circular construction
in \cref{thm:circular-backbone}. The lower bound also applies with
$\ell$ replaced by $\ell+W$ if the backbone has $W$ equal-sign
adjacencies. Retaining one site from each constant run restores
alternation, with the entire backbone deleted in the constant cyclic
case.

\section{Sharp growth in arbitrary metrics}
\subsection{Complementing a metric ball}
The next estimate supplies both the radial comparison for the exact
threshold and a way to control large charges in arbitrary subsystems.

\begin{theorem}[A quantitative transfer on every metric]
\label{thm:ball-transfer}
Let $X$ be an $n$-point metric space, $n\geq2$, of diameter $D$. Let
$0<s\leq1/2$, $w_{ij}=d(i,j)^{-s}$, and $I\subset X$ have size $k$
with $T=n-2k\geq2$. Put
\[
 c=\frac16+\frac1{4e},\qquad
 b=2ks\log 2+c(n-1)^2s^2.
\]
If $b<1$, there is an open metric ball $B$ such that
\begin{align}
 \abs{I\triangle B}&=k+1,\nonumber\\
 \operatorname{cut}(I\triangle B)-\operatorname{cut}(I)
 &\geq (T-1)(1-b)D^{-s}.
 \label{eq:ball-transfer}
\end{align}
\end{theorem}

\begin{proof}
Normalize $D=1$. Give each unselected point sign $\epsilon_i=1$ and
each selected point sign $\epsilon_i=-1$. Complementing the membership
of a ball changes the cardinality by its sign sum. Its cut gain is
\[
 G(B)=\sum_{i\in B,\ j\notin B}\epsilon_i\epsilon_j d(i,j)^{-s},
\]
since only pairs crossing the ball change their status.

\paragraph{Choice of center.}
Repeatedly choose a shortest pair among all remaining opposite-sign
pairs, writing $x$ for its negative and $y$ for its positive, and
remove both points. Break ties arbitrarily. Fix any of
the $T$ surviving positives $p$. At each step $p$ was available, so
$d(x,y)\leq d(x,p)$ and $d(p,y)\leq2d(p,x)$.
For $i\ne p$ put $r_i=d(p,i)$ and $\ell_i=-\log r_i$. At time $t\geq0$
take $B_t=\{i:d(p,i)<e^{-t}\}$ and write
\[
 S(t)=\sum_{i\ne p:\,\ell_i>t}\epsilon_i,\qquad
 Z=\{t\geq0:S(t)=0\}.
\]
Thus $Z$ gives precisely the admissible flips along this family,
including all sufficiently large times. A matched pair contributes
negatively to $S$ only for $\ell_y\leq t<\ell_x$, an interval of
length at most $\log 2$. Unmatched points never contribute negatively.
With $u_+=\max(u,0)$ this gives
\begin{equation}\label{eq:ball-shortage}
 \int_0^\infty (-S(t))_+\,dt\leq k\log 2.
\end{equation}

\paragraph{A continuous quantity across all radii.}
Suppose every admissible gain is strictly smaller than $(T-1)(1-b)$.
There are finitely many balls, so choose $0\leq g<1-b$ with
$G(B_t)\leq (T-1)g$ on $Z$. Define
\[
 A(t)=\sum_{i\ne p}\epsilon_i
     \min\{1,e^{s(\ell_i-t)}\}-(T-1)g e^{-st}.
\]
This continuous, piecewise smooth function starts at $(T-1)(1-g)>b$,
tends to zero and satisfies $A'=s(S-A)$ almost everywhere.
Let $P(t)=\min\{1,\max\{0,A(t)\}\}$. Where $0<A<1$ and $S\geq1$,
$P$ cannot decrease. Where $S<0$, its rate of decrease is at most
$s(1-S)\leq2s(-S)$ by integrality. On $Z$ the rate is at most
$s A_+$. These bounds apply almost everywhere, since clipping has
derivative zero on the constant parts. Integrating on finite intervals
and passing to the limit gives
\begin{equation}\label{eq:ball-drop}
 b<P(0)\leq2sk\log 2+s\int_Z A(t)_+\,dt .
\end{equation}

\paragraph{Paying for radial approximation only while a pair is split.}
On $Z$ the signed mass of $B_t$ is one, so the signs in
$B_t\setminus\{p\}$ sum to zero. Consequently
\[
 A(t)= e^{-st}\left(\sum_{j\notin B_t}\epsilon_j r_j^{-s}-(T-1)g\right)
 \leq e^{-st}\!\!\sum_{i\in B_t\setminus\{p\},\,j\notin B_t}
 \epsilon_i\epsilon_j (r_j^{-s}-d(i,j)^{-s}).
\]
Here we used $G(B_t)\leq(T-1)g$ and canceled the center's exact row.
For each unordered pair away from $p$ with $r_i<r_j$, its possible
contribution is confined to $\ell_j\leq t<\ell_i$, of length
$L=\log(r_j/r_i)$. Equal radii never split. Put $z=e^{-L}=r_i/r_j$.
Since $e^{-st}r_j^{-s}\leq1$ and
$1-z\leq d(i,j)/r_j\leq1+z$, the integral of the positive part of
this summand over $Z$ is at most
\[
 \begin{cases}
 L[1-(1+z)^{-s}]\leq sL e^{-L}\leq s/e,&\epsilon_i=\epsilon_j,\\
 L[(1-z)^{-s}-1]\leq 2s/3,&\epsilon_i\ne\epsilon_j.
 \end{cases}
\]
For the second inequality, convexity in $s$ bounds the expression by
$2sL(1/y-1)$ with $y=\sqrt{1-z}$. Now
$L=-\log(1-y^2)\leq y^2/\sqrt{1-y^2}$, by $2\sinh(u/2)\geq u$
at $u=L$. Hence
\[
 L(1/y-1)\leq y\sqrt{(1-y)/(1+y)}\leq1/3 .
\]
To see $9y^2(1-y)\leq1+y$, for $y\leq1/3$ the left side is at most
one, and otherwise it is at most $4/3$.

There are at most $(n-1)^2/4$ opposite-sign pairs away from $p$,
and fewer than $(n-1)^2/2$ pairs in total. Starting with $s/e$ per
pair and adding $(2/3-1/e)s$ for each opposite pair yields
\[
 \int_Z A(t)_+\,dt\leq c(n-1)^2s .
\]
This contradicts \eqref{eq:ball-drop}. Restoring the diameter proves
\eqref{eq:ball-transfer}.
\end{proof}

\subsection{The exact minimum for small exponents}
\begin{theorem}[Eventual exact metric staircase]
\label{cor:metric-order}
Let $m\geq2$, $0<s\leq0.0705$ and $s\leq\log_2(m/(m-1))$.
Every $(m-1)$-shore on a $2m$-point metric admits a bisection of
at least its cut weight. The improvement is strict if
$s<\log_2(m/(m-1))$. This covers the full range through the endpoint
for every $m\geq21$.
When $s=\log_2(m/(m-1))$, write $I$ for the shore and $q=2^{-s}$. The best
bisection ties its cut exactly when, after rescaling, all cross
distances are one, all distances within $I^c$ are two, and
\[
 \operatorname{cut}_{I}(U)\leq (2-q)\abs U\bigl(\abs I-\abs U\bigr)
 \qquad(U\subseteq I).
\]
Consequently, for every $0<s\leq0.0705$,
\[
 K_{\min}^{\rm metric}(s)
 =2\left(\left\lfloor(1-2^{-s})^{-1}\right\rfloor+1\right).
\]
For all metrics on $2\leq n\leq K$ sites with diameter $D$ and
$0<s\leq1/K$, every interior layer $N$ and every potential satisfy,
with $c=1/6+1/(4e)$,
\[
 \Delta_N(v)\geq [1-Ks\log 2-c(Ks)^2]D^{-s}>0 .
\]
\end{theorem}

\begin{proof}
We have $\log 2<7/10$ and $e>5/2$ by the exponential series, so
$\log 2+c<1$. If $ns\leq1$, then
$b<ns\log 2+c(ns)^2<1$. Apply \cref{thm:ball-transfer} to a maximizing
shore at every $k<\lfloor n/2\rfloor$. This proves strict increase
of the full profile up to the middle. It applies also to every even
induced subsystem, whose diameter is at most $D$. Now
\eqref{eq:cut-lower} gives the stated energy bound.

\paragraph{Two surviving centers.}
Assume every bisection has cut weight at most that of the given
shore $I$. Set $n=2m$, $k=m-1$ and $h=\log 2$. The hypotheses give
$k(2^s-1)\leq1$, $skh\leq1$ and $s(n-1)\leq2/h+s<2.96$. We use
$0.6931<h<0.6932$ (for the lower bound take the first four terms
of $2\operatorname{arctanh}(1/3)$, and for the upper bound sum the
remaining geometric majorant). In particular
$20(2^{0.0705}-1)>1$ by the quadratic Taylor lower bound,
which verifies the stated range of $m$.
Normalize the diameter to one
and use the matching of \cref{thm:ball-transfer}. Denote its two
surviving positives by $p,p'$, put $r=d(p,p')$ and $u=-\log r$.
Use $S_p,Z_p,A_p,P_p$ from that proof at
center $p$ with $g=0$, so $P_p(0)=1$. All estimates apply also with
the centers exchanged.

For each matched pair $(x,y)$ let $J_p(x,y)$ be the interval of
times when $x$ is inside the ball and $y$ outside. Its length is
$\lambda_p(x,y)=(\log(d(p,y)/d(p,x)))_+\leq h$. Write
\[
 D_p(t)=\sum_{(x,y)}\mathbf 1_{J_p(x,y)}(t),\qquad
 \delta_p(x,y)=h-\lambda_p(x,y),\qquad \theta=\frac{d(p,x)}r.
\]
We have $S_p(t)\geq\mathbf 1_{\{t<u\}}-D_p(t)$, counting the
other survivor. If $\theta<1/2$, the matching gives
$d(x,y)\leq\theta r$ while $d(p',x)\geq(1-\theta)r$. Hence
\begin{equation}\label{eq:other-survivor-deficit}
 \delta_{p'}(x,y)\geq\log(2(1-\theta))\geq 1/2-\theta .
\end{equation}
The last bound follows from $\log(1+z)\geq z/2$ on $[0,1]$.

Put $H=2.8$, $\rho=0.35$, $\tau=e^{-H}<0.061$, $v=u+H$,
$w=e^{sH}<1.219$ and take a lower bound for $\log(1+1/w)$,
\[
 \gamma=\begin{cases}
 0.619,&s\leq0.055,\\
 0.599,&s>0.055 .
 \end{cases}
\]
Call a pair near $p$ if at least one of its endpoints is at distance
less than $\rho r$ from $p$. Let $B$ be the number of such pairs at
the center under consideration. A pair near both survivors has $x$
near one and $y$ near the other.

\paragraph{The contribution at ordinary radii.}
Since $P_p\leq1$, clipping and the bound on $S_p$ imply
$-P_p'\leq sD_p+s\mathbf 1_{\{t\geq u\}}P_p$ almost everywhere.
Integrating with factor $W(t)=\exp(s\min\{H,(t-u)_+\})$ gives
\[
 1\leq s\int_0^v W(t)D_p(t)\,dt+wP_p(v).
\]
Set $a_p=s\int_v^\infty D_p(t)\,dt$ and
$Y_p=[v,\infty)\cap Z_p\cap\{D_p=0\}$. Where $D_p\geq1$,
$-P_p'\leq s(D_p+P_p)\leq sD_p(1+P_p)$. Where $D_p=0$ we
have $S_p\geq0$, so a decrease requires $S_p=0$. Integrating the
derivative of $\log(1+P_p)$ from $v$ to infinity gives
\[
 \log(1+P_p(v))\leq a_p+E_p,\qquad
 E_p=s\int_{Y_p}\frac{P_p(t)}{1+P_p(t)}\,dt .
\]
Since the integral of $WD_p$ is nonnegative, replacing $wP_p(v)$
by its minimum with one preserves the first integral inequality.
By concavity on $[0,1/w]$ and monotonicity thereafter,
$\min(1,wP_p(v))\leq\log(1+P_p(v))/\gamma$. Thus, writing
$\lambda=\lambda_p(x,y)$ in a summand,
\begin{equation}\label{eq:survivor-budget}
 \frac1s\leq\sum_{(x,y)}\left[
 \int_{J_p(x,y)\cap[0,v]}W(t)\,dt
 +\frac1\gamma\abs{J_p(x,y)\cap[v,\infty)}\right]
 +\frac{E_p}{s\gamma}.
\end{equation}
Since $w\gamma\leq1$, the bracket is at most $\lambda/\gamma$,
or $w\lambda$ when
$\theta=d(p,x)/r\geq e^{-H}$.

\paragraph{A radial estimate on complete matched pairs.}
At $t\in Y_p$ every matched pair is wholly inside or wholly outside
the ball. Indeed $D_p=0$ prohibits a negative contribution and
$S_p=0$ then prohibits a positive one. For an inner pair let $a$ be
its larger radius about $p$. Its length is at most $e^{-\lambda}a$,
by the matching. For an outer site of radius $R$ the two radial
terms cancel in the estimate of \cref{thm:ball-transfer}, leaving
a signed difference of two actual weights times $e^{-st}$.
Both distances are at least $R-a$ and differ by at most
$e^{-\lambda}a$. Hence, putting $z=a/R$, the cost is at most
\[
 (1-z)^{-s}-\bigl(1-(1-e^{-\lambda})z\bigr)^{-s},
\]
since $e^{-st}R^{-s}\leq1$. Ignore the finitely many boundary times.
Sum these nonnegative bounds separately over outer sites belonging
to near pairs, giving $U(t)$, and all other outer sites, giving
$V(t)$. Then
\[
 \frac{P_p(t)}{1+P_p(t)}
 \leq\frac{U(t)}{1+U(t)}+V(t)
 \leq \tfrac12\sqrt{U(t)}+V(t).
\]

For an outer near pair with smaller radius $b$ and split length
$\mu$ the other radius is at least $be^\mu$. Put
\[
 c_l=\frac{s(s+1)\cdots(s+l-1)}{s\,l!},\qquad
 f_l(\lambda)=1-(1-e^{-\lambda})^l,\quad
 g_l(\lambda)=1+e^{-l\lambda},\quad
 \xi_l=\frac{g_l(h)}{f_l(h)} .
\]
Expanding both differences bounds their sum by
$s\sum_{l\geq1}c_l f_l(\lambda)g_l(\mu)(a/b)^l$. Thus it is at most
$s\psi_\lambda(\log(e^{-t}/a))\phi_\mu(\log(b/e^{-t}))$ by
Cauchy--Schwarz, where
\[
 \psi_\lambda(z)^2=\sum_{l\geq1} c_l\xi_l f_l(\lambda)^2e^{-2lz},
 \qquad
 \phi_\mu(z)^2=\sum_{l\geq1} c_l\xi_l^{-1}g_l(\mu)^2e^{-2lz}.
\]
Summing over inner and outer pairs separately and taking the
arithmetic-geometric mean bounds $\sqrt{U(t)}/2$ by $\sqrt s/4$
times the sum of all the indicated $\psi$ and $\phi$ values.
Every inner pair is near. Each near pair contributes on just one
half-line in each role, so its integrated cost is at most
$\sqrt s/4$ times the sum of its two integrals on $[0,\infty)$.

Here are explicit bounds on these integrals. First
\[
 K=\sum_{l\geq1}\frac{c_l}{2l-1}
 \leq0.859\cdot2\log2+0.141\cdot2<1.474 .
\]
Indeed each $c_l$ is convex in $s$ by its polynomial expansion.
At $s=0$ sum $1/(l(2l-1))$ by partial fractions, and at $s=1/2$
integrate $2((1-z^2)^{-1/2}-1)/z^2$ from zero to one, obtaining two
by $z=\sin\alpha$. By Cauchy--Schwarz against $e^{-z}$,
\[
 \int_0^\infty\psi_\lambda(z)\,dz
 \leq \left(\sum_{l\geq1}\frac{c_l\xi_l f_l(\lambda)^2}{2l-1}\right)^{1/2},
\]
and similarly for $\phi_\lambda$ with $\xi_l^{-1},g_l$.
At $\lambda=h$ a split integral improves both bounds. Substituting
$x=e^{-z}$ gives the common integral $\int_0^1\sqrt{F(x)}\,dx$ with
\[
 F(x)=\sum_{l\geq1} c_l(1-4^{-l})x^{2l-2}.
\]
Its integral without the square root is at most
$K-1/4-1/96<1.214$ since $c_2\geq1/2$. The mean of $F$ on
$[0,0.8]$ is below $0.92$, by integrating the majorant
\[
 0.75+0.51x^2+0.37x^4+0.30x^6+0.25x^8+
 \frac{0.22x^{10}}{1-0.8^2}
\]
from the recurrence for $c_l$. Applying Cauchy--Schwarz on the
two pieces gives an upper bound
$0.8\sqrt{0.92}+\sqrt{0.2(1.214-0.8\cdot0.92)}<1.08$,
since the expression increases with the first mean up to $1.214$.
For $h/2\leq\lambda\leq h$ we have
$\abs{f_l'}\leq1$ by the binomial theorem and
$\abs{g_l'}\leq l2^{-l/2}\leq1.2$. Since $1\leq\xi_l\leq3$,
the triangle inequality at each $z$, followed by Cauchy--Schwarz
on the differences, bounds the growth of the two integrals together
by $(\sqrt3+1.2)\sqrt K\,(h-\lambda)$. For $\lambda<h/2$ use
$(\sqrt3+2)\sqrt K<4.54\leq2.16+7(h-\lambda)$.
In these bounds we allocate separately to each integral the bound
$1.08$ at $h$ plus the indicated bound on its growth, or use
$\sqrt{3K}$ and $2\sqrt K$ respectively when $\lambda<h/2$.
Consequently the initial allowance for the contribution to $E_p/s$
from $U$ per near pair is at most
\[
 \sqrt s\,(0.54+1.75\delta_p).
\]

\paragraph{Truncating the two half-lines.}
Only the outer role of a pair with $\theta\geq1/4$ and $\lambda>0$
can occur after $v$. Its smaller radius is $\theta r$, so the
$\phi_\lambda$ integral starts at $\log(\theta/\tau)$.
Since $c_l\leq1$ and $g_l\leq2$, we have
$\phi_\lambda(z)\leq2e^{-z}/\sqrt{1-e^{-2z}}$.
The integral is therefore less than $0.51$, using $4\tau<0.244$.
For these pairs use the smaller allowance
$\sqrt s(1.08+0.51)/4$, retaining $1.08$ for the unused inner role.
We can likewise retain just $1.08$ for the unused inner role if
$\lambda=0$ and $\theta\geq\rho$.

For pairs with $\theta<\tau$ and $\lambda>0$, set
$q_*=\min\{1,a/(\tau r)\}$ and subtract $0.86q_*$ from the
inner integral bound before multiplying by $\sqrt s/4$. Indeed
the inner role at $t\geq v$ requires
$0<z=\log(e^{-t}/a)\leq-\log q_*$. The discarded tail is at least
$(\sqrt3/2)q_*$ by the first term
$\psi_\lambda(z)\geq\sqrt3 e^{-\lambda}e^{-z}$.

There is a further common saving when $B>0$. Among the near pairs choose one
maximizing $a$ and one minimizing $a$, where $a$ is the maximum of
the two radii. When $U>0$, the first cannot be inside (then every
near pair would be inside) and the second cannot be outside.
If $U$ is ever positive the minimum of $a$ is below $\tau r$,
so the second pair did not use the allowance $0.51$.
The first pair has an unused inner allowance of at least
$1.08-0.86$, and the second has an unused outer allowance of at
least $1.08$. The resulting saving is at least
$(2\cdot1.08-0.86)\sqrt s/4=0.325\sqrt s$.
We distribute this by subtracting an additional $0.325\sqrt s/B$
from every pair with $\theta<\tau$ and $\lambda>0$. These
allowances stay nonnegative even for $B=1$, so this also works
if $U$ vanishes identically.

\paragraph{Assigning the exterior error.}
For an inner pair set $q_*=\min\{1,a/(\tau r)\}$ as above.
If $q_*=1$ it incurs no cost in $V$. Otherwise the duration is
at most $\log(1/q_*)$. For an outer site in $V$, retain
$e^{-st}R^{-s}\leq(\tau/\rho)^s$ and use $a/R\leq q_*\tau/\rho$.
The mean value theorem bounds the integrated cost in $E_p/s$ by
\[
 s e^{-\lambda}\tau\,\frac rR\,T(q_*)q_*\log(1/q_*),
 \qquad T(z)=(\tau/\rho)^s(1-z\tau/\rho)^{-1-s}.
\]
Here $T(z)<1.24$ throughout $[0,1]$. If $\lambda=0$ simply use
$s(n-1)<2.96$, $r/R\leq1/\rho$ and $z\log(1/z)\leq1/e$
to charge the inner pair less than $0.236$.

For the other inner pairs sum $r/R$ first. The other survivor
contributes one. Each of the $k-B$ exterior pairs $(x,y)$, meaning
those that are not near $p$, contributes at most
$3+L_p(x,y)$ where
\[
 L_p(x,y)=\left(\frac r{d(p,x)}+\frac r{d(p,y)}-3\right)_+ .
\]
Assign the excess to that exterior pair. Its total charge in
\eqref{eq:survivor-budget} from all inner pairs is bounded by
$sk\tau\cdot1.24 L_p/(e\gamma)\leq0.068 L_p$.
Assign the remainder to the inner pair. This contributes to $E_p/s$
at most
\[
 \tau s[3(k-B)+1]e^{-\lambda}T(q_*)q_*\log(1/q_*).
\]
For $s>0.055$ we can use $3sk+s<4.31$ since the quadratic
exponential lower bound gives $sk\leq1/h-s/(2+sh)$.
The numerical bounds on exponentials here and below may be
checked by summing through degree $30$ for $0\leq z\leq6$ and
bounding the remainder by $(z^{31}/31!)/(1-z/32)$.

\paragraph{Combining the two centers.}
Charge each bracket of \eqref{eq:survivor-budget} to its pair,
adding the preceding estimates for $E_p/s$ divided by $\gamma$.
We claim that the combined charge per pair at $p,p'$ is at most
$2(2^s-1)/s$, strictly less for near pairs.

For a pair near neither survivor, compare the split interval at
$p$ to $[u,u+h]$, of integral $(2^s-1)/s$. Its length shortfall
saves at least $\delta_p$, since $W\geq1$. Its right endpoint,
if nonempty, is $u-\log\theta$. Only $\theta<1/2$ can increase the
integral by shifting it right. Since $\theta\geq0.35$, the shift
is at most $4(1/2-\theta)\leq4\delta_{p'}$ by
\eqref{eq:other-survivor-deficit}. The resulting increase is at most
$4hsw\delta_{p'}<0.24\delta_{p'}$ when $\delta_{p'}>0$, and zero
otherwise. Also $L_p\leq4\delta_p+5.6\delta_{p'}$.
Indeed if $\lambda=0$ use $2/\rho-3<4h$. Otherwise use
\[
 L_p\leq\frac{\delta_p+3(1/2-\theta)_+}{\rho},
 \qquad \delta_{p'}\geq\frac{2(1/2-\theta)_+}{1.3},
\]
by $e^{-\lambda}\leq1/2+\delta_p$ and
$\log(1+z)\geq z/(1+z)$. Adding both estimates proves the
claim strictly unless both deficits vanish, since
$0.24+0.068(4+5.6)<1$.

For a pair near $p$, first suppose $\theta<\tau$ and $\lambda>0$.
It is not near $p'$ and $L_{p'}=0$ since $d(p,y)\leq2\theta r$. At $p'$ the
split ends by $u-\log(1-\theta)$ and has length at most
$-\log(1-\theta)$, so its charge is at most
$(1-\theta)^{-s}[-\log(1-\theta)]<1.08\theta$.
Put $X=sB$ and $z=q_*$. We claim that the combined charge
multiplied by $\gamma$ is at most
\[
 h+0.54\sqrt s-0.325s^{3/2}/X
 +D\,T(z)z\log(1/z)-f z,\qquad
 D=0.0305(3sk+s-3X).
\]
Here take $f=0.215\sqrt s-0.041$ for $s\leq0.055$ and
$f=0.215\sqrt s-0.020$ otherwise. To verify the estimate, put
$J=(\log(a/(\tau r)))_+$. Then $\theta=\tau ze^{J-\lambda}$.
The portion of the split interval before $v$ has length $J$,
so the bracket multiplied by $\gamma$ is at most
$\lambda-(1-w\gamma)J$. This saving covers the increase in the
opposite charge caused by $e^J$, since
$1.08\gamma\theta(1-e^{-J})\leq0.041J<(1-w\gamma)J$
for $J>0$. We can therefore use $\tau ze^{-\lambda}$ in place
of $\theta$ in that charge. Substitute $e^{-\lambda}\leq1/2+\delta_p$
and $\lambda=h-\delta_p$. The total coefficient of
$\delta_p$ is negative since
\[
 1.75\sqrt s+0.061(4.4\cdot1.24/e+1.08\gamma)<1 .
\]
The remaining terms give the claim.

For $s\leq0.055$ the arithmetic-geometric mean inequality bounds
the amount above $h$ by
\[
 0.54\sqrt s+0.0613-2\sqrt{0.325\cdot0.0417}\,s^{3/4}
 +(0.041-0.215\sqrt s)_+<0.162,
\]
using $DT(z)/e\leq0.0613-0.0417X$ and monotonicity of the
displayed bound. This suffices since $0.8552<2h\cdot0.619$.

For $s>0.055$ we have $f>0$. We may take the maximum of
$DT(z)z\log(1/z)-fz$ over $0<z\leq0.45$. Indeed the derivative
of $T(z)z\log(1/z)$ divided by $T(z)$ is
\[
 \left(1+\frac{(1+s)\tau z}{\rho-\tau z}\right)\log(1/z)-1,
\]
which is negative for $0.45\leq z\leq1$ since the parenthesis
is below $1.23$ and $\log(1/0.45)<0.8$. On the smaller interval
$T(z)\leq0.175^{0.055}(1-0.175\cdot0.45)^{-1.071}<1$.
Thus the maximum is at most $D e^{-1-f/D}$. Take
$c_*=0.292$ for $0.055<s<0.065$, and $c_*=0.283$ for $s\geq0.065$.
Using $D\leq0.0305\cdot4.31$ and the lower endpoint of the
respective range for $f$ gives $e^{-1-f/D}<c_*$.
By the arithmetic-geometric mean inequality the amount above $h$
is at most
\[
 0.54\sqrt s+0.0305\cdot4.31c_*
 -2\sqrt{0.325\cdot0.0305\cdot3c_*}\,s^{3/4}.
\]
At either fixed $c_*$ this increases with $s$. Substituting
$0.065$ and $0.0705$ respectively gives upper bounds $0.1522$
and $0.1556$, both strictly below
$\gamma(2h+sh^2)-h$ on the corresponding range. This proves
the required strict estimate for these pairs.

\paragraph{The other near pairs.}
For $\tau\leq\theta<1/4$ and $\lambda>0$ the charge at $p$ is at most
$w\lambda+\sqrt s(0.54+1.75\delta_p)/\gamma$, maximized at
$\lambda=h$. This is below $1.015$ for $s\leq0.055$, and below
$1.086$ otherwise. Neither endpoint is near $p'$ and
$L_{p'}\leq1/0.75+1/0.5-3=1/3$. Thus the charge at $p'$ is at
most $0.288e^{0.288s}+0.068/3<0.317$. The sum is below
$2h+sh^2$ in either range.
For $1/4\leq\theta<\rho$ and $\lambda>0$, the bracket at $p$ is
bounded by the integral of $W$ on $[u+h,u+2h]$, at most
$2^s(2^s-1)/s<0.746$. Adding the shorter integral allowance gives
less than $0.923$. If the pair is not near $p'$ and $\lambda_{p'}>0$,
then $L_{p'}\leq2/0.65-3$, so the charge there is at most
$0.431e^{0.431s}+0.068(2/0.65-3)<0.451$.
For any exterior pair with zero split length the sole charge is
at most $0.068(2/\rho-3)<0.185$.

Finally a near pair with $\lambda=0$ pays at most
$(0.2656\cdot4.54/4+0.236)/0.599<0.898$
at $p$. If $x$ is also near $p$ then $y$ is closer or equally
close, so the pair is not near $p'$ and its opposite charge
is at most $0.451$. If only $y$ is near $p$, there is no $V$
contribution and the charge is less than
$0.2656(1.08+2\sqrt{1.474})/(4\cdot0.599)<0.390$. The opposite
charge is at most $0.746+0.185$ if the pair is not near $p'$,
using the same comparison with $[u+h,u+2h]$.
If it is near both centers, the negative endpoint near one of them
must be at least $(1-\rho)r/2>r/4$ from that center, so the preceding
$0.923$ bound applies there. These sums are below $2h$.

Adding \eqref{eq:survivor-budget} at the two centers gives
$2/s\leq2k(2^s-1)/s\leq2/s$. Thus all deficits vanish.

\paragraph{Return to a point addition.}
Now \eqref{eq:other-survivor-deficit} gives $d(p,x)\geq r/2$ for
every matched negative. Adding $p$ gains at least
\[
 r^{-s}-(1-2^{-s})\sum_{(x,y)}d(p,x)^{-s}
 \geq r^{-s}\bigl[1-k(2^s-1)\bigr].
\]
Thus $k(2^s-1)=1$ and both survivor additions tie. Equality forces
every matched pair $(x_i,y_i)$ to satisfy, after rescaling $r/2$ to one,
\[
 d(p,x_i)=d(p',x_i)=d(x_i,y_i)=1,\qquad
 d(p,y_i)=d(p',y_i)=2 .
\]
Here $d(x_i,y_i)=1$ follows by the triangle inequality and matching.
Since the first removed pair was shortest, $t_{ij}=d(x_i,y_j)\geq1$.
For $i\ne j$ we have $d(y_i,y_j)\leq1+t_{ij}$. Subtracting the
constant identity $(k+1)2^{-s}-k=0$, the gain from adding $y_j$
is at least
\[
 \sum_{i\ne j}\bigl[(1+t_{ij})^{-s}-2^{-s}+1-t_{ij}^{-s}\bigr].
\]
Each summand increases strictly from zero at $t_{ij}=1$. Thus every
cross distance is one, and equality of all the point gains forces
every distance within $I^c$ to be two.

Conversely, under these distance conditions a bisection switches
some $U\subseteq I$ and $\abs U+1$ positive sites. For $a=\abs U$
it gains $\operatorname{cut}_{I}(U)+q(a+1)(k+1-a)$ and loses
$2a(k-a)+k$. Since $q(k+1)=k$, the asserted internal cut condition
is exactly nonpositivity of every gain, with equality at $a=0$.
This proves the classification and the bisection assertion.

Finally, a smallest failing system has even size $2m$ and
$M_{m-1}>M_m$ by the hereditary identity. Thus for $0<s\leq0.0705$ it must have
$m>(1-2^{-s})^{-1}$. The unit-edge $K_{m-1,m+1}$ construction of
the preceding section attains the first such integer.
\end{proof}

\subsection{Cut gains at large imbalance}
\label{sec:high-imbalance}

When many positives survive the matching, an energy minimization on
the survivors selects a center and a starting radius for which the
radial argument costs only $O(sn/T)$ at imbalance $T$.
Throughout this subsection $X$ is an $n$-point metric space, $n\geq2$,
with diameter at most $D$, weights $d(i,j)^{-s}$ and $0<s\leq1/2$. Set
\[
 H_n=9sn.
\]

\begin{lemma}[Ball reversal at large imbalance]\label{lem:high-imbalance}
If $I\subset X$ has $T=n-2\abs I\geq2$ and $T>H_n$, there is an
open ball $B$ with $\abs{I\triangle B}=\abs I+1$ and
\[
 \operatorname{cut}_X(I\triangle B)-\operatorname{cut}_X(I)
 \geq (1-H_n/T)(T-1)D^{-s}.
\]
\end{lemma}

\begin{proof}
Give $I$ negative signs and its complement positive signs.
Remove shortest opposite pairs $(x,y)$, negative first, as in
\cref{thm:ball-transfer}. Write $P$ for the $T$ surviving positives.
For each $p\in P$ put
\[
 W_p=\sum_{q\in P\setminus\{p\}}d(p,q)^{-s},\qquad
 R_p=W_p^{-1/s},\qquad
 L_p=\sum_{i\in X\setminus\{p\}}\max\{d(p,i),R_p\}^{-s}.
\]
The open ball of radius $R_p$ contains no other survivor. On $P$
form the symmetric matrix $K$ with $K_{pp}=W_p$ and
$K_{pq}=d(p,q)^{-s}$ for $p\ne q$. Let $\sigma$ minimize
$\sigma^\top K\sigma$ on the probability simplex, with value $a>0$.
Variation toward each vertex gives $(K\sigma)_q\geq a$, with equality
on the support by averaging. Summing over $q$ gives
$2\sum_p\sigma_p W_p\geq Ta$.

For any $i\in X$ take $q$ in the support nearest to $i$. For $p\ne q$
in the support we have $d(p,q)\leq2d(p,i)$, while the term at $q$
is capped by $W_q$. Thus
\[
 \sum_{p\in P}\sigma_p\max\{d(p,i),R_p\}^{-s}
 \leq 2^s(K\sigma)_q=2^s a .
\]
Summing over $i$ gives $\sum_p\sigma_p L_p\leq2^sna$.
Choose $p$ with $L_p/W_p\leq2^{1+s}n/T\leq h:=3n/T$.

Rescale distances so $R_p=1$, hence $W_p=1$ and $L_p\leq h$.
Write $r_i=d(p,i)$, $B_t=\{i:r_i<e^{-t}\}$ for $t\geq0$,
$S(t)=\sum_{i\in B_t\setminus\{p\}}\epsilon_i$ and $Z=\{S=0\}$.
There are $m_p=\abs{B_0}-1\leq L_p$ points besides $p$ in $B_0$.
For $g=(1-H_n/T)W_p$ define
\[
 A(t)=\sum_{i\ne p}\epsilon_i\min\{1,(e^t r_i)^{-s}\}-g e^{-st},
 \qquad Q(t)=\min\{1,A(t)_+\}.
\]
Since $r_y\leq2r_x$ in each removed pair, we obtain
\[
 A(0)\geq (H_n/T)W_p-(1-2^{-s})L_p
 \geq H_n/T-sh=2sh.
\]
Suppose all gains on $Z$ are less than $g$. As $A'=s(S-A)$ almost
everywhere and $A$ tends to zero, the clipping argument of
\eqref{eq:ball-drop} gives
\[
 Q(0)\leq 2s m_p\log 2+s\int_Z A(t)_+\,dt .
\]
Indeed only negatives in $B_0$ can contribute to the shortage,
each for at most $\log 2$ units of time. Subtracting the actual
gain on $Z$ gives
\[
 A(t)\leq e^{-st}
 \sum_{i\in B_t\setminus\{p\},\,j\notin B_t}
 \epsilon_i\epsilon_j(r_j^{-s}-d(i,j)^{-s}).
\]
On a split pair $e^{-st}r_j^{-s}\leq\max\{1,r_j\}^{-s}$, since
$t\geq0$ and $r_j\geq e^{-t}$. Retaining this factor in the
split-pair estimate of \cref{thm:ball-transfer} bounds the integrated
positive part by $(2s/3)\max\{1,r_j\}^{-s}$ per pair. The interval
still has length at most $\log(r_j/r_i)$. Summing first over $j$
and then over the $m_p$ possible inner endpoints gives
\[
 Q(0)\leq 2sh\log 2+\tfrac23 s^2m_p L_p
 \leq 2sh\log 2+\tfrac23 s^2h^2 <2sh .
\]
Here $3sh=H_n/T<1$, so this contradicts $Q(0)\geq2sh$.
In the original units $W_p\geq(T-1)D^{-s}$, proving the bound.
\end{proof}

\begin{corollary}\label{cor:high-imbalance}
For any $I\subseteq X$ put $q=\abs{n-2\abs I}$ and
$\delta=n\bmod 2$. There exists a shore $J$ of imbalance at most
$\max\{1,H_n\}$ satisfying
\begin{equation}\label{eq:high-imbalance-profile}
 4\bigl(\operatorname{cut}_X(J)-\operatorname{cut}_X(I)\bigr)
 \geq D^{-s}\bigl(q^2-\delta-2H_n q\bigr)_+.
\end{equation}
If $M_k(X)$ is nondecreasing through $\lfloor n/2\rfloor$, one may
take any maximizing shore of either central size for $J$.
In particular this choice applies to every proper subsystem of a
failure minimal in site count for universal convexity.
\end{corollary}

\begin{proof}
Complement $I$ if needed so that $\abs I\leq n/2$. Apply
\cref{lem:high-imbalance} until $T\leq\max\{1,H_n\}$. Each step gains
at least $(T-1-H_n)D^{-s}$ and has positive gain. For the omitted
steps down to imbalance $\delta$ this lower bound is nonpositive.
Summing $T-1$ over $T=q,q-2,\ldots,\delta+2$ gives
$(q^2-\delta)/4$, and there are at most $q/2$ steps. This proves
\eqref{eq:high-imbalance-profile}. Monotonicity and complement symmetry
give the central comparison. On a proper subsystem of a minimal
failure, the potential $v_i=-\tfrac12\sum_{j\ne i}w_{ij}$ gives
canonical minima $-M_k(X)/2$. Convexity at this potential implies
the required monotonicity by symmetry.
\end{proof}

\section{Dimension-free Gaussian estimates and a first lower bound}
\label{sec:unrestricted-growth}

\begin{theorem}[Euclidean growth exponent]\label{thm:unrestricted-growth}
Uniformly over all Euclidean dimensions,
\[
 K_{\min}^{\rm E}(s)=
 \Omega\!\left(\frac{s^{-2}}{\log(1/s)\log\log(1/s)}\right),\qquad
 \lim_{s\downarrow0}\frac{\log K_{\min}^{\rm E}(s)}{\log(1/s)}=2 .
\]
In particular $K_{\min}^{\rm E}(s)/K_{\min}^{\rm metric}(s)\to\infty$.
\end{theorem}

The proof has two parts. We compare a putative failure with a random
central cut to control an integral of signed energies. We then choose
a sequence of nested components along which that control rules out
a failure. All estimates in this section concern $s\downarrow0$.

\subsection{The induction and its first violation}
Put $B=10\log(1/s)$ and $L=1/s$. Suppose along a sequence
$s\downarrow0$ that $N=K_{\min}^{\rm E}(s)=o(s^{-2}/(B\log B))$.
Choose $\xi\to\infty$ with $\xi\leq\log B$ so slowly that
\[
 \lambda=s\xi\sqrt{B\log B},\qquad \alpha=s\xi B,\qquad
 \lambda\sqrt N=o(1).
\]
In particular $s\alpha N=o(1)$. All implicit constants below are
absolute.

\paragraph{A stronger induction statement.}
For each $2\leq n\leq N$ consider every system of $n$ distinct
Euclidean sites of diameter $D$. Write $\delta=n\bmod2$.
Use the common cutoff $H=1/(4\alpha)$. For any signs $\epsilon_i$
of total $T$ with $2\leq T\leq H$,
let $G_*$ be four times the gain from their cut to a maximizing
central cut. We seek the estimate
\begin{equation}\label{eq:inductive-profile}
 G_*\geq D^{-s}\bigl[(1-\alpha)(T^2-\delta)-\lambda\sqrt n(T-\delta)\bigr].
\end{equation}
For $T=\delta$ it holds trivially. By \cref{thm:cut-criterion} a
minimum failure violates it at $n=N$, $T=2$. Choose a violation
with least $n$, then least $T$, and normalize $D=1$. Fix this
configuration and these signs until the end of Section~4.

\begin{lemma}[Consequences of minimality]\label{lem:minimal-profile}
Every proper subsystem has a central optimum among all cuts.
We have $n\leq s^{-2}$ and $\sqrt n>\lambda/(36s)$.
Every charge-one ball reversal gains strictly less than
$g=(1-\alpha)(T-1)-\lambda\sqrt n/2$.
\end{lemma}
\begin{proof}
The assumption on $N$ gives $n\leq s^{-2}$ for small $s$.
If $\sqrt n\leq\lambda/(36s)$, then $sn=o(1)$,
so \cref{cor:metric-order,cor:high-imbalance} give a central comparator
with error at most $18snT\leq\lambda\sqrt n(T-\delta)$, a contradiction.
By minimality in $T$, every ball with sign sum one gives cut gain
strictly less than
\[
 g=(1-\alpha)(T-1)-\lambda\sqrt n/2>0,
\]
since flipping it reduces $T$ by two and the two right sides of
\eqref{eq:inductive-profile} differ by $4g$.
For every proper subsystem the central cut maximizes among all sizes
by minimality of $N$ and the self-dual potential. This allows
\cref{cor:high-imbalance} even at imbalances above the induction range.

\end{proof}
For the remainder of this section put
$h=T-1-g=\alpha(T-1)+\lambda\sqrt n/2$, so $0<h\leq1/4+o(1)$.

\subsection{Gaussian energy and component parity}
Let $\mathcal P_z$ be the components formed by edges of length at
most $e^{-z}$. They refine as $z$ increases, have diameters at most
$ne^{-z}$, and different components are separated by more than $e^{-z}$.
Write $P_{\rm odd}(z)$ for the number of odd components. For real $z$ put
\[
 K_z(i,j)=\exp(-e^{2z}d(i,j)^2),\quad
 V(z)=\epsilon^\top K_z\epsilon,\quad
 J=\sup_{t\geq-20B}\int_t^{t+L}(V(z)-P_{\rm odd}(z))_+\,dz.
\]
Write $V_C(z)$ for the same energy restricted to $C$. The Gaussian
is a Gram matrix of unit vectors by expanding the exponential of
the inner product after positive diagonal scaling. Thus $0\leq V\leq n^2$
and $J$ is finite. We will bound $J$ by comparing with a random
central cut. First we estimate the error in using the parity count
as a reference energy. A component of odd cardinality cannot cancel
when collapsed to a single site.
\paragraph{Parity at the Gaussian scale.}
Put $a_0=\tfrac12\log B$. For $D\in\mathcal P_{z-a_0}$ write
$W_D(z)=(V_D(z)-1)_+$.

\begin{lemma}[Integrated parity error]\label{lem:parity}
For the Gaussian energy above there exists a nonnegative function
$E$ with $\int_{\mathbb R}E(z)\,dz\lesssim n\log B$ satisfying
\begin{equation}\label{eq:gaussian-integrated-parity}
 (P_{\rm odd}(z)-V(z))_+\leq E(z),\qquad
 \sum_D W_D(z)\leq(V(z)-P_{\rm odd}(z))_++E(z).
\end{equation}
\end{lemma}
\begin{proof}
For a component $D$ put $M_D=\min_{p\in D}\sum_{i\in D}d(p,i)$.
The distance between two Gram vectors is at most $\sqrt2 e^z d(i,j)$.
Replacing all vectors of an odd component by that of a minimizing site
gives a signed sum of norm at least one, so
$\min(V_D,1)\geq1-2\sqrt2\min(1,e^z M_D)$ there.
Consequently we may take
\[
 E(z)=P_{\rm odd}(z)-P_{\rm odd}(z-a_0)+2\sqrt2\sum_{D\in\mathcal P_{z-a_0}}
        \min(1,e^z M_D)+\left|V(z)-\sum_D V_D(z)\right|.
\]
The first term integrates to at most $na_0$ by monotonicity.
The last integrates to at most
$n^2\int_{\sqrt B}^\infty e^{-v^2}\,dv/v=o(1)$ by separation.

For the middle term, build a tree by processing edges in increasing
order of length and keeping only edges joining different components.
Ties can be resolved arbitrarily. This reproduces the components
at each threshold once all edges of that length have been processed.
On joining $A,C$ by an edge of length $r$, with $m=|C|\leq |A|$,
retain the center of $A$ as a trial center. Each diameter is bounded
by its $M$, hence
\[
 M_{A\cup C}\leq M_A+M_C+m(M_A+r+M_C).
\]
Write $F(M,r)=\int_{-\infty}^{-\log r}\min(1,e^{u+a_0}M)\,du$.
For $y=e^{a_0}M/r$ this equals $y$ when $y\leq1$ and $1+\log y$
otherwise. Multiplication of $M$ by $c\geq1$ costs at most $\log c$.
Using $M_{A\cup C}\leq3(m+1)\max(M_A,M_C,r)$ gives
\[
 F(M_{A\cup C},r)-F(M_A,r)-F(M_C,r)
 \leq1+a_0+\log(3(m+1)).
\]
Summing the left sides integrates each component over its lifetime
in $u=z-a_0$, since singleton terms vanish. The logarithmic charges
sum to $O(n)$ by distributing each equally among the smaller part.
Its size at least doubles between charges to any site, so the cost
per site is $O(\sum_{j\geq0}(j+1)2^{-j})$. This proves
\eqref{eq:gaussian-integrated-parity}.

\end{proof}

\subsection{Comparison with a random central cut}
The boundary will lie beyond the interval of interest. Restricting
the Gaussian energy to pairs in a common cell gives another Gaussian
scale average in expectation.

\begin{lemma}[Local Gaussian excess]\label{lem:gauss-excess}
Under the minimality assumptions of \cref{lem:minimal-profile},
\begin{equation}\label{eq:local-gaussian-budget}
 J\lesssim n\log B+BT^2 .
\end{equation}
\end{lemma}
\begin{proof}
We choose the random boundary before balancing the signs within
its cells. This separates the cost inside each cell from the
interactions across the boundary.

\paragraph{A random boundary and its signed energies.}
Fix $t\geq-20B$ and draw $u$ uniformly on $[t+2L,t+3L]$.
Conditional on $u$, make a preliminary partition $\mathcal A$ by
random hyperplanes with
\[
 \Pr(i,j\text{ in the same preliminary cell}\mid u)=
 \exp(-e^u d(i,j)).
\]
For completeness, take a standard Gaussian direction $g_0$ in the
finite-dimensional span and the range $R(g_0)$ of the site projections.
Tilt the Gaussian law by $R(g_0)/\mathbb E R(g_0)$ and choose the
threshold uniformly between the extreme projections. The chance of
separation in this trial is
$\sqrt{2/\pi}\,d(i,j)/\mathbb E R(g_0)$ by integration over the
threshold. Use a Poisson number of independent trials with mean
$e^u\mathbb E R(g_0)/\sqrt{2/\pi}$ and group sites with identical
outcomes. The displayed probability follows from the Poisson series.

Call a component stable if common to $\mathcal P_{u-10B}$ and
$\mathcal P_{u+10B}$. Let $b_*$ be their odd count and $d_u$ the
difference between fine and coarse component counts. At most $2d_u$
fine groups are outside the stable components. In particular
\[
 b_*\leq P_{\rm odd}(y)\leq b_*+2d_u\quad(|y-u|\leq10B),\qquad
 \mathbb E d_u\leq 20sBn
\]
by integrating the component count jumps. Call the partition good
if each fine component stays intact and each preliminary cell has
diameter at most $e^{-u+B}$. Conditional on $u$, failure costs at most
$n^2(e^{-10B}+\exp(-e^B))$ in probability by the union bound on
short edges and distant pairs. On this event of goodness every stable
component is exactly one cell, since a cell cannot span coarse groups.

For any fixed $v\in[-5B,B]$, the conditional expectation of
$\sum_{A\in\mathcal A}V_A(u+v)$ is a mixture of $V$ at shifted scales.
Indeed, for $x\geq0$,
\[
 e^{-x}=\frac2{\sqrt\pi}\int_0^\infty
 e^{-r^2-x^2/(4r^2)}\,dr .
\]
The right side equals one at zero, and differentiation at $x>0$
followed by $r\mapsto x/(2r)$ gives its negative. Draw $r>0$ with
density $2e^{-r^2}/\sqrt\pi$ independently of $u$ and set $w=-\log(2r)$.
Multiplying entries by the same-cell probability gives the asserted
mixture with scale $u+\tfrac12\log(e^{2v}+e^{2w})$.
For the sum of squared preliminary charges, the same statement holds
with shift $w$ alone. The event $|w|>B$ costs $O(e^{-B})$ in probability.
Otherwise both shifts have magnitude at most $2B$. For each fixed
such shift $\theta$,
\[
 \mathbb E_u V(u+\theta)\leq
 \mathbb E_u b_*+2\mathbb E_u d_u+sJ
\]
by the definition of $J$, since the shifted interval starts above
$-20B$. The negligible tail is bounded using $V\leq n^2$.

Put $p_C=|C|\bmod2$ and $q_C=|\sum_{i\in C}\epsilon_i|$ for any
subset. On a good partition let
\[
 Q_0=\sum_{\text{stable }D}(q_D^2-p_D)
       +\sum_{\text{other }A\in\mathcal A}q_A^2,\qquad
 Z(v)=\sum_{\text{other }A\in\mathcal A}V_A(u+v).
\]
Here and below the other cells are those outside the stable components.
The stable energies differ in total from the corresponding squared
charges by $O(n^4e^{-18B})$ throughout the indicated range of $v$,
by their diameter bound. Subtracting $b_*$ in the mixture estimates gives
\[
 \mathbb E\left[\mathbf1_{\rm good}
   \left(Q_0+B^{-1}\int_{-5B}^B Z(v)\,dv\right)\right]
 \lesssim sJ+sBn .
\]
Indeed the omitted bad event costs at most $n$ times its probability
when subtracting $b_*$, since the energies are nonnegative.
We also control the interactions above the boundary. Define
\[
 Z_\infty=\int_B^\infty e^{sv}
 \sum_{\substack{i,j\text{ in different}\\\text{preliminary cells}}}
 K_{u+v}(i,j)\,dv .
\]
The separation probability is at most $e^u d(i,j)$, so each expected
summand before the weight is at most $e^{-v}$ using $x e^{-x^2}\leq1$.
Hence $\mathbb E Z_\infty\lesssim n^2 e^{-(1-s)B}=o(1)$.
Fix a good realization satisfying
\begin{equation}\label{eq:boundary-charge}
 Q_0+B^{-1}\int_{-5B}^B Z(v)\,dv\lesssim sJ+sBn,\qquad
 Z_\infty\leq1 ,
\end{equation}
which exists by Markov's inequality.

\paragraph{Pairing odd cells and absorbing close pairs.}
Choose a representative in each odd preliminary cell. Repeatedly
pair the two closest remaining representatives, breaking ties
arbitrarily. For each pair whose representative distance is at most
$e^{-u+3B}$, merge its cells into one even cell. Keep all other cells
unchanged. This gives a partition $\mathcal C$ with diameters at most
$D_u=e^{-u+4B}<1$. Every stable cell is unchanged by coarse separation.
In particular every terminal cell is proper. The Gram triangle inequality
and $(x+y)^2\leq2x^2+2y^2$ give
\[
 Q:=\sum_{C\in\mathcal C}(q_C^2-p_C)\leq2Q_0,\qquad
 \sum_{\text{other }C\in\mathcal C}V_C(u+v)\leq2Z(v).
\]
Choose a maximizing central cut on every terminal cell. Independently
orient even cells by fair coins. Orient each remaining pair of odd
cells with opposite total signs, using one independent fair coin per
pair. Use a fresh coin for the final singleton representative if present.
This produces a central sign vector $\epsilon'$ with expected Gaussian
energy $V'(z)$. Merging close pairs ensures that any correlated
distinct terminal cells are individually small compared with their
separation.

Let $G$ be four times the total internal gain. For $2\leq q_C\leq H$
use \eqref{eq:inductive-profile} on $C$, complementing if necessary.
Its bracket is positive and we can use $D_u$ for its diameter.
For $q_C>H$ use \eqref{eq:high-imbalance-profile}. As $q_C^2\leq
2(q_C^2-p_C)$ whenever $q_C\geq2$, Cauchy--Schwarz gives
\[
 G\geq D_u^{-s}(Q-R),\qquad
 R\lesssim \alpha Q+\lambda\sqrt{nQ}
      +\mathbf1_{\{\max_C q_C>H\}}(sn/H)Q .
\]
Here an error $18s|C|q_C$ is at most $18snq_C^2/H$ in the last
range. If this range occurs, $Q\gtrsim H^2$ while $sBn=o(H^2)$
since $n\leq s^{-2}$. Thus \eqref{eq:boundary-charge} gives
$Q=O(sJ)$ in that case. Consequently
\begin{equation}\label{eq:boundary-error}
 R/s\leq o(n)+o(1)J .
\end{equation}
Indeed $(\alpha/s)Q\lesssim\alpha J+\alpha Bn$ and
$(\lambda/s)\sqrt{nQ}\lesssim(\lambda/\sqrt s)(\sqrt{nJ}+\sqrt B n)$,
with $\lambda\sqrt{B/s}=o(1)$, while $sn/H=4s\alpha n=o(1)$.

\paragraph{Comparing the energies below the boundary.}
For distinct points the change of variables $x=e^{2z}d(i,j)^2$ gives
\[
 d(i,j)^{-s}=c_s\int_{\mathbb R}e^{sz}K_z(i,j)\,dz,\qquad
 c_s=s/\Gamma(1+s/2),\qquad c_s/s=1+O(s).
\]
Let $F(z)$ be $V(z)-V'(z)$ restricted to ordered pairs in different
terminal cells. The expected gain is bounded by the central optimum, so
\[
 T^2-\delta>G+c_s\int_{\mathbb R}e^{sz}F(z)\,dz .
\]
For $z\leq u-5B$ the omitted internal difference is
$Q+O(n^2e^{-2B})$ by the diameter bound. Its main term is paid for
by $G$ since $(c_s/s)e^{-5sB}\leq e^{-4sB}$. For $z\leq-20B$,
$V(z)-V'(z)=T^2-\delta+O(n^2 e^{-40B})$ by the unit diameter.
Integration there pays the left side up to $O(sBT^2)$.

On $u-5B\leq z\leq u+B$, the original contribution to $F(z)$ is
bounded below by $-2Z(z-u)-O(s^3)$. Indeed stable components are
separated from all others by more than $e^{-u+10B}$, and on the
remaining sites the full Gaussian energy is nonnegative. Subtract
the internal energies of the other terminal cells. The comparator
contribution before subtraction is at most $O(s^3)$, since only
paired odd cells correlate. Up to $z=u-2B$, move each such cell to
its representative at total cost $O(n^2e^{-B})$ by the Gaussian
Lipschitz bound $O(e^z)$. The resulting terms are nonpositive by
opposite orientation. Above $u-2B$ all such distances are at least
$e^{-u+3B}/2$, so the entries are negligible. Finally the weighted
integral of $|F|$ above $u+B$, with weight $e^{s(z-u)}$, is bounded
by $2Z_\infty$, since merging removes cross pairs. Combining these
estimates and dividing by $c_s e^{su}$ gives
\begin{equation}\label{eq:coarse-payment}
 \int_{-20B}^{u-5B}e^{s(z-u)}(V(z)-V'(z))\,dz
 \lesssim R/s+BT^2+B(sJ+sBn)+1 .
\end{equation}
All accumulated Gaussian approximation errors here are $o(1)$
even after division by $s$, since $n\leq s^{-2}$.

For $z\leq u-5B$, collapse all terminal cells to representatives
at total cost $O(n^2e^{-B})$ in $V'(z)$. Even cells disappear.
The remaining representatives have the law of the independent
pair orientations on the original list of odd preliminary cells,
with the close pairs removed. Restoring those pairs can only increase
the expected energy, each adding $2(1-\exp(-e^{2z}d^2))$ for its
distance $d$. Thus, with $l$ the number of odd preliminary cells,
\[
 V'(z)\leq l-2\sum_{\text{pairs of length }d}\exp(-e^{2z}d^2)+O(s^3).
\]
Let $N(z)$ count representatives remaining after processing pairs
of length at most $r=e^{-z}$. The right side is at most
$N(z)+2\sum_{d\leq r}e^{2z}d^2+O(s^3)$, where the sum runs over
pairs and contributes at most one per pair upon integration, including
the factor two. Each preliminary cell lies in a single component
of $\mathcal P_z$, so the original representative count in each
component has its parity. Each processed pair lies within one
component. The remaining representatives are mutually farther apart
than $r$. In a component with $k\geq2$ remaining representatives,
walk around its tree, traversing each edge twice. The cyclic order
of first visits gives a tour of length greater than $kr$ and at most
twice the tree length by the triangle inequality. Components with
zero or one remaining representative contribute exactly their parity.
Thus, writing $d_e$ for tree edge lengths,
\[
 0\leq N(z)-P_{\rm odd}(z)\leq2e^z\sum_{e:\,d_e\leq e^{-z}}d_e .
\]
Each edge contributes two to the integral of the right side.
Consequently
\[
 \int_{-20B}^{u-5B}e^{s(z-u)}(V'(z)-P_{\rm odd}(z))_+\,dz=O(n).
\]
By \eqref{eq:gaussian-integrated-parity}, the integral on the left
of \eqref{eq:coarse-payment} therefore dominates
\[
 e^{-3}\int_t^{t+L}(V(z)-P_{\rm odd}(z))_+\,dz-O(n\log B),
\]
since the weight is at least $e^{-3}$ there.
Taking the supremum and using \eqref{eq:boundary-error} gives
$J\lesssim n\log B+BT^2+o(1)J$. This proves
\eqref{eq:local-gaussian-budget}.

\end{proof}

\subsection{Descent through positive components}
The excess estimate is useful only if we can find one center
whose losses at successive scales are small. We first specify
the admissible paths, and then choose a path using the estimate.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/public/figures/riesz_descent.png}
\caption{Components of seven collinear signed sites at three decreasing
distance cutoffs. Blue circles have charge $+1$ and orange diamonds
have charge $-1$. The labels give total charges. The selected positive
component (blue outline) first has a unique positive child and then
two possible positive children. The example illustrates the choice
of a path. The proof tests descendants five levels ahead.}
\label{fig:descent}
\end{figure}
At levels $j=0,1,\ldots$ use $\mathcal P_{jB}$. Start with the
whole space at level zero and descend through groups of positive
signed sum. If just one descendant five levels down has positive
sum, move one level to the child containing it, necessarily positive.
Otherwise select any two positive descendants by a fixed rule and
jump five levels to one of them. The choice will be made below.
Every jump strictly decreases the size. The descent ends in a positive singleton $p$, continued
unchanged thereafter. Mark block zero and, for each jump starting
at level $k$, all nonnegative blocks $j$ with $|j-k|\leq 6$.
Here block $j$ is $[jB,(j+1)B]$.

For an unmarked $j$ the five steps from level $j-1$ to $j+4$
are one-level moves. The group $D$ containing $p$ at level $j-1$
has just one positive descendant at level $j+4$, and it contains $p$.
Indeed all groups on these five steps are positive, and the first
step tests uniqueness at level $j+4$. Marking blocks before a jump
prevents a later choice in a nonpositive sibling from invalidating
this assertion.

Write $\ell_i=-\log d(p,i)$ for $i\ne p$,
$B_t=\{i:d(p,i)<e^{-t}\}$, $S(t)=\sum_{i\in B_t}\epsilon_i-1$ and
\[
 A(t)=\sum_{i\ne p}\epsilon_i\min\{1,e^{s(\ell_i-t)}\}-g e^{-st},
 \qquad P(t)=\min\{1,A(t)_+\}.
\]
\begin{lemma}[Growth away from branching]\label{lem:unmarked}
For any admissible path, on unmarked blocks in the band
$h/2\leq P(t)\leq3h/4$ one has $P'\geq s/2$ almost everywhere
outside the times when the ball splits a level $j+2$ group.
The total variation over these exceptional times is $o(h)$.
\end{lemma}
\begin{proof}
In each unmarked block $j$ the ball stays inside $D$. If it splits a
level $j+2$ group, some $i\ne p$ satisfies $|t-\ell_i|\leq2ne^{-B}$
by the diameter bound and the reverse triangle inequality. These
times have total length $O(n^2e^{-B})$, with $|P'|\leq2sn$ almost
everywhere. Otherwise the ball contains the unique positive descendant
at level $j+4$ and omits only nonpositive ones in $D$. Thus $S\geq0$.
Where $S\geq1$ the clipped function cannot decrease since $A'=s(S-A)$.

\paragraph{Zero sign sum away from branching.}
When $S=0$ at the remaining times, every omitted level $j+4$ group
in $D$ has charge zero, since the total charge of $D$ is at least one.
The ball gives an admissible flip. As in \cref{thm:ball-transfer},
\[
 A(t)\leq e^{-st}
 \sum_{i\in B_t\setminus\{p\},\,l\notin B_t}
 \epsilon_i\epsilon_l(d(p,l)^{-s}-d(i,l)^{-s}).
\]
For $l\notin D$, the ratio $d(p,i)/d(p,l)$ is at most $e^{-B}$,
so each scaled summand has magnitude at most $2se^{-B}$.
For the terms in $D$, sum first over each omitted neutral level
$j+4$ group. Its diameter is at most $ne^{-(j+4)B}$, and distances
from it to $p$ and $i$ exceed $e^{-(j+2)B}$ because no level $j+2$
group is split. Subtract the value at a representative of the
neutral group. The mean value theorem bounds the scaled difference
per term by $2s e^{2sB}ne^{-2B}$. Hence at unmarked nonsplit times
with $S=0$ we have
\[
 P(t)\lesssim sn^2e^{-B}+sn^3e^{2sB-2B}=o(h).
\]
Throughout the band $h/2\leq P\leq3h/4$ at unmarked nonsplit times
we therefore have $S\geq1$ and $P'\geq s/2$ almost everywhere.
The exceptional split times cost $O(sn^3e^{-B})=o(h)$ in variation.

\end{proof}

\subsection{Losses near a branching scale}
Extend each marked block by $B$ on either side. Merge intervals
whose distance is at most $2B$, filling the gaps. Write $U$
for the resulting union. Its intervals cover the marked blocks with
a buffer of $B$ at each end. For $-2B\leq t\leq0$ the same formula for $A$ gives
$P(t)=h+O(sBT)=h+o(h)$.

Set $a=s^{-1}\log\Gamma(1+s/2)=O(1)$ and write $D_z(p)$ for the
component of $\mathcal P_{z-a_0}$ containing $p$.
\begin{lemma}[Passage across a marked interval]\label{lem:passage}
For each component $[v,w]$ of $U$ one can choose endpoints within $B$
of $v,w$, respectively, so that the resulting intervals are disjoint
apart from possible endpoints and cover all marked blocks. On replacing
$P$ by linear interpolation on each interval, its decrease on any
subinterval is bounded by
\begin{equation}\label{eq:passage-loss}
 O(ne^{-B})+s\int_{v+a}^{w+a}\left(4+\sqrt{W_{D_z(p)}(z)}\right)\,dz .
\end{equation}
\end{lemma}
\begin{proof}
Define
\[
 Y(t)=s\int_{-\infty}^t e^{s(z-t)}
       \left(\sum_i\epsilon_i K_{z+a}(p,i)-1\right)\,dz-g e^{-st}.
\]
This is an average of $A(t-r)$ against the probability density
$\kappa(r)=-\frac{d}{dr}\exp(-e^{2(r+a)})$. Indeed the Gaussian
at $z+a$ averages the indicators $\mathbf1_{\{z-r<\ell_i\}}$,
and $\int e^{sr}\kappa(r)\,dr=e^{-sa}\Gamma(1+s/2)=1$.
At every endpoint $t$ of $U$, restricting the average to $|r|\leq B$
and renormalizing costs $O(ne^{-B})$, by the exponential left tail
and superexponential right tail, also with the factor $e^{sr}$.
Thus the clipping of $Y(t)$ lies between the minimum and maximum
of $P$ on $[t-B,t+B]$ up to that error.

Use the groups $D\in\mathcal P_{z-a_0}$ and the estimate on
$\sum_D W_D(z)$ from \eqref{eq:gaussian-integrated-parity}.
The Gaussian field at $p$ has magnitude at most
$2+\sqrt{W_{D_z(p)}(z)}$, by Cauchy--Schwarz inside this group
and the negligible Gaussian entries outside. For each component
interval $[v,w]$ of $U$, this gives
\[
 Y(w)\geq e^{-s(w-v)}Y(v)-
 s\int_{v+a}^{w+a}\left(3+\sqrt{W_{D_z(p)}(z)}\right)\,dz .
\]
Clipping to $[0,1]$ costs at most an additional $s(w-v)$ in this
lower estimate with the prefactor replaced by one. Choose a minimum
of $P$ in the left endpoint window and a maximum in the right one.
The resulting intervals cover all marked blocks, in order without
overlap. Replace $P$ by linear interpolation on each such interval.
The asserted bound follows from the estimate on $Y(w)$ and the two
endpoint errors.
\end{proof}

\paragraph{Spreading the choices over disjoint groups.}
For each jump starting at $k$, use the interval
$I_k=[(k-12)B,(k+12)B]$. Include $I_0$ also for the initial mark.
These intervals cover $U+a$, including the filled gaps. For $z\in I_k$
the group $D_z(p)$ lies inside the ancestor $A_k$ of $p$ at level
$\max(0,k-14)$, known before the jump. Define its cost by
\[
 C_k=\int_{I_k}
 \max_{\substack{D\in\mathcal P_{z-a_0}\\D\subseteq A_k}}
       \sqrt{W_D(z)}\,dz .
\]
Partition the nonnegative starting levels into consecutive batches
of $\lfloor L/(3B)\rfloor$ levels.
\begin{lemma}[Choice of a path]\label{lem:path}
One can choose the jumps in each
batch, given all previous choices, so that the number of jumps is
$O(\log n)$ and
\begin{equation}\label{eq:batch-loss}
 s\sum_k C_k\lesssim s\sqrt{B(J+n\log B)}=o(h)
\end{equation}
in that batch, including the initial mark if applicable.

\end{lemma}
\begin{proof}
Choose either descendant by a fair coin at each jump
in the batch. The conditional probability of making at least $j$
jumps is at most $\min(1,n2^{-j})$, since distinct prefixes of $j$
choices lead to disjoint nonempty groups. Thus the expected count
is $O(\log n)$. Consider all possible jump nodes $\nu$ after exactly $j$
choices in this batch. Each occurs with probability $2^{-j}$. Their
ancestors $A_{k(\nu)}$ have multiplicity at most $16$. Indeed the
first $\max(0,j-4)$ decisions give disjoint groups for distinct
prefixes, and each ancestor is contained in the group reached after
that prefix since four jumps advance at least twenty levels.
All $I_{k(\nu)}$ fit into one interval of length $L$ starting above
$-20B$. Cauchy--Schwarz inside each integral and the bound on
$\sum_D W_D$ therefore give
\[
 \sum_\nu C_{k(\nu)}^2\lesssim B(J+n\log B).
\]
Here each cost is evaluated at its own node. Since there are at most
$2^j$ nodes, the expected cost at this depth is at most a constant
times $2^{-j/2}\sqrt{B(J+n\log B)}$. Sum over $j$, treating the initial
mark separately by the same estimate. Both count and cost can be kept
within three times their expectation bounds in the batch. The choices
terminate because sufficiently fine groups are singletons.
The last equality in \eqref{eq:batch-loss} uses
\eqref{eq:local-gaussian-budget}, since
\[
 s\sqrt{B(J+n\log B)}
 \lesssim s\sqrt{nB\log B}+sBT
 \lesssim h/\xi .
\]

\end{proof}

\begin{proof}[Proof of \cref{thm:unrestricted-growth}]
Use the path of \cref{lem:path} and the interpolation of
\cref{lem:passage}. In any time interval of length $L$, interpolated pieces have total
length $O(B^2)=o(L)$ and total downward variation $o(h)$. Indeed
each batch meets only $O(\log n)$ jump windows, so no merged interval
can span an entire batch. All pieces meeting the given interval are
therefore covered by a bounded number of neighboring batches, and
\eqref{eq:passage-loss} and \eqref{eq:batch-loss} apply, with
$O(Bne^{-B}+sB\log n)=o(h)$ additional error. Indeed
$\sqrt n>\lambda/(36s)=\xi\sqrt{B\log B}/36$ and $\xi\leq\log B$,
so decreasing $\log n/\sqrt n$ gives
$sB\log n/(\lambda\sqrt n)=O(\xi^{-2})$.

The interpolated function starts at the first chosen minimum with
value $h+o(h)$ and ends at zero in the limit. Take its last crossing
of $3h/4$ before its first crossing of $h/2$. If the intervening
time is at most $L$, the total decrease is $o(h)$, impossible.
Otherwise in the first $L$ units the unmarked nonsplit portion
outside interpolation gains at least $s(L-o(L))/2$, and the losses
are $o(h)$. This contradicts containment in the crossing band.
The logarithmic limit follows from \cref{cor:euclidean-size}.
\end{proof}

\section{Near-quadratic growth by nested random partitions}

\begin{theorem}[Near-quadratic lower bound]\label{thm:poisson-descent}
Uniformly over all Euclidean dimensions,
\[
 K_{\min}^{\rm E}(s)=
 \Omega\!\left(\frac{s^{-2}}{(\log\log(1/s))^2}\right)
 \qquad(s\downarrow0).
\]
\end{theorem}

We retain the comparison at a random boundary from
\cref{lem:gauss-excess}. The change is in the choice of the
center. We refine a random partition on a shorter logarithmic scale.
Where the signed field is substantially negative, independent parts
of the refinement detect a second positive descendant. A choice
between two positive descendants can then be made over this shorter
interval. We still allow jumps over long intervals, but take their
potentially costly alternative with small probability.

\subsection{The refined energy estimate}
Throughout this section we use the following scales. The diameter
is normalized only after choosing a first violation.
Set
\[
 B=100\log(1/s),\qquad A=200\log B,\qquad
 L=1/s,\qquad m=\lceil B/A\rceil .
\]
Suppose along a sequence that $N=K_{\min}^{\rm E}(s)=o(s^{-2}/A^2)$.
Choose $\xi\to\infty$ sufficiently slowly that
$\lambda=s\xi A$ satisfies $\lambda\sqrt N=o(1)$ and $\xi\leq\log B$.
Use
\[
 \alpha=sB^2,\qquad \beta=sB^{10},\qquad H=1/(4\lambda).
\]
As before, for $n\leq N$ and $2\leq T\leq H$ we seek
\[
 G_*\geq D^{-s}
 \big[(1-\alpha)(T^2-\delta)-(\lambda\sqrt n+\beta)(T-\delta)\big].
\]
The right side is positive, and a minimum failure violates it at
$T=2$. Take the least violating $n$, then the least $T$, and
normalize the diameter to one. The gain on reversing any subset
of charge one is strictly less than
\[
 g=(1-\alpha)(T-1)-(\lambda\sqrt n+\beta)/2>0.
\]
Write $h_0=T-1-g$ and $h=\min(h_0,1/2)$. In particular
$h\gtrsim\lambda\sqrt n+\beta$, and $sBT=o(h_0)$.
Every proper subsystem has a central optimum among all sizes.

Fix this first violation for the remainder of Section~5.
\begin{lemma}[Refined Gaussian excess]\label{lem:refined}
With $K_z,V$, the parity count $P_{\rm odd}$ and $J$ as in
Section~4, using the present $B$, we have
\begin{equation}\label{eq:fine-gaussian-budget}
 J\lesssim n\log B .
\end{equation}
\end{lemma}
\begin{proof}
Here are the changes in that comparison. For any $t\geq-20B$ take
the preliminary partition at $u\in[t+2L,t+3L]$ as in
\eqref{eq:boundary-charge} and merge close pairs of odd cells by
the same rule. These steps precede any use of the profile on cells.
The new bound on the error in the internal gain is
\[
 R\lesssim(\alpha+\beta)Q+\lambda\sqrt{nQ}
       +\mathbf1_{\{\max_C q_C>H\}}(sn/H)Q ,
 \qquad Q\lesssim sJ+sBn .
\]
Indeed $\sum_{q_C\geq2}(q_C-p_C)\leq Q$, and the high-imbalance
bound still has positive bracket since $sn/H=4s\lambda n=o(1)$.
Also $sBn=o(H^2)$, so an occurrence above $H$ again gives $Q=O(sJ)$.
Thus $R/s=o(1)(n+J)$ as in \eqref{eq:boundary-error}.
The expected gain in units of four is strictly less than
$(1-\alpha)(T^2-\delta)$. The contribution from $z\leq-20B$ in the
proof of \eqref{eq:coarse-payment} pays this upper bound up to $o(s)$,
since $(c_s/s)e^{-20sB}\geq1-\alpha$. Hence \eqref{eq:coarse-payment}
holds with the term $BT^2$ omitted. The same greedy pairing and
integrated parity estimates give
$J\lesssim n\log B+o(1)J$, as claimed.
\end{proof}

\paragraph{The exponential kernel and its field.}
Write
\[
 K^e_z(i,j)=\exp(-e^z d(i,j)),\qquad
 f_p(z)=\sum_i\epsilon_i K^e_z(p,i).
\]
Set
\[
 V^e_D(z)=\sum_{i,j\in D}\epsilon_i\epsilon_j K^e_z(i,j),
 \qquad V^e=V^e_X .
\]
The mixture used for the random boundary gives
$K^e_z=\mathbb E_w K_{z+w}$, with $w=-\log(2r)$ and
$r$ of density $2e^{-r^2}/\sqrt\pi$ on the positive half-line.
In particular $K^e_z$ is a Gram matrix of unit vectors.
For $D\in\mathcal P_{z-\log B}$ set
\[
 W(z)=\sum_D(V^e_D(z)-1)_+ .
\]
\begin{lemma}[Integrated exponential energy]\label{lem:laplace}
On every interval $I$ of length at most $L$ starting above $-10B$
we have
\begin{equation}\label{eq:fine-laplace-budget}
 \int_I W(z)\,dz\lesssim n\log B,\qquad
 V^e(z)\leq n+W(z)+n^2 e^{-B}.
\end{equation}
\end{lemma}
\begin{proof}
Indeed the second bound follows by separation. The integral of
$(V^e-P_{\rm odd})_+$ is at most $J+O(n)$ by the mixture. Translating $P_{\rm odd}$
by $w$ costs at most $n|w|$ in integral, $\mathbb E|w|<\infty$,
and shifts $w<-10B$ cost at most $Ln^2\Pr(w<-10B)=o(1)$.
For the bound on $W$ repeat \eqref{eq:gaussian-integrated-parity}
with $a_0=\log B$. Now the Gram distance is at most
$\sqrt{2e^z d(i,j)}$. To make the change explicit, use
$M_D=\min_{p\in D}\sum_{i\in D}\sqrt{d(p,i)}$ and the error
$2\sqrt2\min(1,e^{z/2}M_D)$ per odd component. At a merge of edge
length $r$ the same triangle bound for $M$ holds with $\sqrt r$ in
place of $r$. The integrated cost function is twice the old piecewise
function at $y=e^{a_0/2}M/\sqrt r$, so each merge costs
$O(1+a_0+\log(1+\min(|C_1|,|C_2|)))$ for its two children $C_1,C_2$.
The between-component error integrates to at most
$n^2\int_B^\infty e^{-v}\,dv/v$. This proves
\eqref{eq:fine-laplace-budget}.
\end{proof}

\begin{lemma}[Field near the constant kernel]\label{lem:initial}
Uniformly in $p$,
\begin{equation}\label{eq:fine-initial-field}
 |f_p(z)-T|\lesssim B^5\sqrt n\,e^z\qquad(z\leq0).
\end{equation}
\end{lemma}
\begin{proof}
As a function of $x=e^z\in[0,1]$ this field has squared integral
$O(nB)$ by $|f_p|^2\leq V^e$, \eqref{eq:fine-laplace-budget} on
$[-B,0]$, and the trivial bound $n$ on the field for $x<e^{-B}$.
Its Taylor polynomial $P$ of degree $\lceil B\rceil$ at zero has
uniform error at most $2nx/\lfloor B\rfloor!$. For any such polynomial
$\|P'\|_\infty\lesssim B^3\|P\|_\infty$ on $[0,1]$. Indeed expand
$P((1+\cos\theta)/2)$ in cosines, whose coefficients are bounded
by $2\|P\|_\infty$, and use $|\sin(k\theta)|\leq k|\sin\theta|$
when differentiating in $x$. Thus $|P|$ is at least half its maximum
on an interval of length $\gtrsim B^{-3}$, giving
$\|P\|_\infty\lesssim B^2\sqrt n$. The derivative estimate and
$P(0)=T$ prove \eqref{eq:fine-initial-field}.
\end{proof}

\subsection{A nested partition with local tests}
Use the hyperplanes from the random boundary, this time in a
Poisson process with time parameter $r\geq1$. On a time interval
of length $l$ use a Poisson count of mean $l$ times the rate
$\mathbb E R(g_0)/\sqrt{2/\pi}$ specified there, independently
on disjoint intervals. Thus two sites have probability $e^{-ld}$
of no separation over such an interval when their distance is $d$.
Write $\mathcal R_j$ for the partition by all outcomes through
time $e^{jA}$, starting with the whole space at $j=0$.
We use only finitely many levels, through a level well beyond
$\max_{i\ne l}(-\log d(i,l))+1000B$ in logarithmic time.
We can extend the finite construction by whole batches as needed,
and continue the eventual singletons indefinitely.

\begin{lemma}[Simultaneous local tests]\label{lem:local-tests}
For all sufficiently small $s$ the Poisson partition admits a
realization with the following properties.
\begin{enumerate}
\item At level $j$ the cell diameters are at most $e^{-jA+B/10}$
and distinct cells have mutual distances greater than $e^{-jA-B/10}$.
\item Put
\[
 M(z)=4+B^{-10}\sqrt{n+V^e(z)} .
\]
For $z\geq8A$ in the finite construction, with $k=\lfloor z/A\rfloor$,
call a site significant if $|f_p(z)|>M(z)$. Outside an exceptional
set $E$, every significant site's neighbors at distance at most
$Be^{-z}$ lie in its cell at level $k-2$. Also, if that cell has
positive charge and its only positive descendant at level $k+3$
contains $p$, then $f_p(z)\geq-M(z)$.
\item Partition nonnegative logarithmic time into batches of length
$A\lfloor L/(4A)\rfloor$. On every batch $I$,
\begin{equation}\label{eq:fine-exception}
 \int_{E\cap I}W(z)\,dz\leq B^{-40}n\log B .
\end{equation}
\end{enumerate}
We require the second property only up to the last level of interest
plus $100B$, leaving at least one further batch for the tests.

\end{lemma}
\begin{proof}
For the first property, require in each time increment from
$e^{(j-1)A}$ to $e^{jA}$ that no pair at distance at most
$e^{-jA-B/10}$ is split and every pair at distance greater than
$e^{-jA+B/10}$ is split. The failure probability is at most
$n^2(e^{-B/10}+\exp(-e^{B/10}/2))$ per increment, hence $o(1)$
even for all the increments of one batch. These requirements imply
the stated property by nesting. At level zero use the unit diameter.

For fixed $z$ with $k\geq8$, first consider the padding condition.
Choose a maximal collection of significant sites at mutual distances
greater than $Be^{-z}$. It contains at most $2B^{20}$ sites. Indeed
their Gram matrix has row sums at most $1+ne^{-B}\leq2$, so the sum of
their squared field values is at most $2V^e(z)$ by the Gram operator
norm bound. Their balls of radius $2Be^{-z}$ contain every required
neighborhood. For any one of these balls, the rate of hyperplanes
splitting its sites is at most
$CBe^{-z}\sqrt{\log(2n)}$. In fact it equals the expected range of
the Gaussian projections of those sites divided by $\sqrt{2/\pi}$,
by the same tilt as in the two-site calculation. Subtract the center
projection, use the normal tail bound on each projection of variance
at most $4B^2 e^{-2z}$, and integrate the union bound.
Thus the probability of any such split up to time $e^{(k-2)A}$
is $O(B^{22}e^{-2A})$. To make the test local, check only increments
ending after logarithmic time $z-B$. All earlier increments already
preserve the required neighborhoods under the first property and
its increment requirements.

For the sign test use $\lceil B^{60}\rceil$ disjoint time intervals,
each of length $e^z$, starting consecutively at time $e^z$.
They end before $e^{(k+3)A}$. Each interval by itself gives an
independent partition. Except with probability at most
$\lceil B^{60}\rceil n^2 e^{-B}$ every such cell has diameter at most
$Be^{-z}$. For a fixed $p$ let $X_p$ be its cell charge in one trial.
Then
\[
 \mathbb E X_p=f_p(z),\qquad \mathbb E X_p^2\leq V^e(z),
\]
since the expected sum of squared cell charges is $V^e(z)$.
Clip the variables symmetrically at $B^{12}\sqrt{n+V^e(z)}$.
Their means change by at most $B^{-12}\sqrt{n+V^e(z)}$ by the
second moment. Except with probability $2n\exp(-cB^{16})$,
the empirical averages of the clipped variables at every site
differ from their original means by less than
$B^{-10}\sqrt{n+V^e(z)}$. This is the bounded-variable exponential
inequality with sample size $\lceil B^{60}\rceil$ and relative
tolerance $B^{-22}/2$ after rescaling to $[-1,1]$.
For a significant $p$ satisfying the padding and uniqueness conditions,
each trial cell is contained in the coarse cell and is a union of
level $k+3$ cells including the unique positive one. Its charge is at
least the coarse charge, since all omitted charges are nonpositive.
All its clipped values are positive, proving the sign test.

Let $E$ record failures of these local padding, diameter and sample
tests. For each fixed $z$ the failure probability is $O(B^{-200})$.
The tests are measurable, for instance by fixing a deterministic
greedy order in the packing and using the finitely many Poisson
arrivals on the time range considered. Integrating against the
deterministic $W$ and using \eqref{eq:fine-laplace-budget} and
Markov's inequality proves \eqref{eq:fine-exception} on any given
batch with probability $1-o(1)$. The batch requirements, including
the increment tests, involve only Poisson increments in that batch
and its two neighbors. They can all hold simultaneously even for
arbitrarily many batches. In order, the conditional failure probability
given all previous successes is at most $1/2$ by induction. Indeed
the current test is independent of the joint tests through three
batches earlier. Conditioning on the two intervening successes costs
at most a factor four by induction, and the unconditional failure
probability is less than $1/8$. This proves the claimed existence.
\end{proof}

\begin{lemma}[Separated field values]\label{lem:packing}
For any sites at mutual
distances greater than $Be^{-z}$ and with $|f_p(z)|>4$,
\begin{equation}\label{eq:fine-packing}
 \sum_p |f_p(z)|^2\lesssim W(z).
\end{equation}
\end{lemma}
\begin{proof}
Group the sites by $D\in\mathcal P_{z-\log B}$. The field outside
the respective group costs at most $ne^{-B}$ per site. Within $D$
the preceding row sum bound gives sum of squares at most $2V^e_D$.
Each contributing $D$ has $V^e_D> 4$, so summing proves
\eqref{eq:fine-packing}, including for a single site.
\end{proof}

\subsection{Two lengths of descent}
Fix a realization from \cref{lem:local-tests}. A short decision
separates positive groups quickly. A long decision preserves the
option of moving to another group when the short test sees no split.
Descend from the root through cells of
positive charge. At level $j$ use the following rules.
\begin{enumerate}
\item If there are two or more positive descendants at $j+5$,
choose between two of them fixed in advance and jump to that level.
Call this a short decision. Otherwise a single step moves to the
child containing the unique positive descendant. This child is
positive, since the current cell is positive.
\item Before taking a single step, check whether there are at
least two positive descendants at $j+4m$, no decision in the
preceding $100m$ levels, and no short decision along the next
$4m$ successive single steps. If all three conditions hold,
make a long decision. The primary choice follows those single
steps. The alternative jumps directly to a different positive
descendant at $j+4m$, fixed in advance.
\end{enumerate}
Continue through the resulting positive singleton $p$ forever.
All decisions have two disjoint possible destinations. Along a
primary choice record all its intervening single steps. A jump to
the alternative can pass over levels where the ancestor of $p$
would have nonpositive charge.

Call logarithmic times $t\geq0$ marked if within $120mA$ of zero
or of any decision time $jA$, including long decisions taking the
primary choice. Two facts relate these decisions to the field.
First, at an unmarked $t$, put $k=\lfloor t/A\rfloor$. The ancestor
at $k-m$ is positive with exactly one positive descendant at $k+3m$,
containing $p$. Indeed no decision can have skipped or prescribed the
step at $k-m$, and the preceding $100m$ levels and following $4m$
steps are free of decisions. Thus all three conditions for a long
decision except multiplicity hold there, proving uniqueness.
Second, for $z\geq8A$ outside the windows
\[
 |z-jA|\leq
 \begin{cases}
 8A &\text{at short decisions},\\
 8mA &\text{at long decisions taking the alternative},
 \end{cases}
\]
the five levels of steps from $k-2$ to $k+3$, now with
$k=\lfloor z/A\rfloor$, are all single steps. This includes steps
prescribed by a primary choice. Their first test and the positivity
of all five steps show that the only positive descendant at $k+3$
of the ancestor at $k-2$ contains $p$. Thus off $E$ we have
$f_p(z)\geq-M(z)$ outside these windows.

\paragraph{Choosing the decisions.}
The short and alternative windows will be charged only for
significant field values off $E$. Use the same batches of starting
levels as for the random partition. For each potential decision node
$\nu$ at level $j$, let $I_\nu$ be its window as displayed above
(even if the alternative is ultimately not taken). Let $D_\nu$ be
its ancestor at $\max(0,j-12)$ for short decisions and
$\max(0,j-12m)$ for long ones. Set
\[
 C_\nu=\int_{I_\nu\cap[8A,\infty)\setminus E}
 \max_{p\in D_\nu}\bigl(|f_p(z)|\mathbf1_{\{|f_p(z)|>M(z)\}}\bigr)\,dz .
\]
This bound on the cost is known before making the decision.

\begin{lemma}[Cost of choosing a path]\label{lem:decisions}
There is a path to a positive singleton $p$ with $O(B^2)$ decisions
in each batch. In each batch the sum of $C_\nu$ over the short
decisions and the long decisions taking the alternative is
$O(\sqrt n\log B)$.
\end{lemma}
\begin{proof}
Fix all decisions before a batch. For all possible short nodes
within that batch, and separately for all possible long ones, we have
\begin{equation}\label{eq:fine-decision-cost}
 \sum_{\nu\ {\rm short}}C_\nu^2\lesssim A n\log B,\qquad
 \sum_{\nu\ {\rm long}} C_\nu^2\lesssim B n\log B .
\end{equation}
Indeed, for a given $z$ in a window, the ancestor level defining
$D_\nu$ is at most $k-2$. Therefore, off $E$, significant sites
selected from disjoint such ancestors are farther apart than
$Be^{-z}$, by padding. For short windows at any one level $j$,
the ancestors are disjoint up to bounded multiplicity. For a fixed
ancestor, follow the common path until the first decision whose
destinations are at or after $j-12$. Earlier decisions are forced,
since at most one of two disjoint destinations can contain the
ancestor. After this first binary choice there are at most $12$
further decisions before level $j$, giving at most $2^{13}$
continuations. There are at most $17$ possible short starting levels
at a given $z$. For long windows meeting at $z$ the ancestors are
disjoint. No two such nodes are on one path by the spacing rule.
Their first different decision starts at least $100m$ levels
before each node and ends at most $4m$ levels after its start,
hence before both ancestor levels. This proves the disjointness.
By \eqref{eq:fine-packing} the sum of the squared integrands at $z$
is thus $O(W(z))$ in either case. All windows of a batch fit into
one interval of length $L$, so Cauchy--Schwarz inside the integrals
and \eqref{eq:fine-laplace-budget} give \eqref{eq:fine-decision-cost}.

At each short decision use a fair coin. At each long decision take
the alternative with probability $\eta=1/m$. Let $p_\nu$ be the
probability of reaching node $\nu$ in this batch. The sum of squares
of the probabilities starts at one, and splitting mass $p$ in
proportions $x,1-x$ decreases it by $2x(1-x)p^2$. Terminate paths
when leaving the batch. Thus
\[
 \sum_{\nu\ {\rm short}}p_\nu^2+
 \eta\sum_{\nu\ {\rm long}}p_\nu^2\lesssim1 .
\]
The expected total cost of short decisions and of long alternatives
is consequently at most
\[
 \sum_{\nu\ {\rm short}}p_\nu C_\nu+
 \eta\sum_{\nu\ {\rm long}}p_\nu C_\nu
 \lesssim\sqrt{An\log B}+\sqrt{\eta Bn\log B}
 \lesssim \sqrt n\log B .
\]
The expected number of decisions is $O(\eta^{-1}\log n)=O(B^2)$
since each has probability at least $\eta$ to halve the cell size,
and sizes never increase. Fix a path within three times both bounds
by Markov's inequality and continue to the next batch. This selects
$p$ with the two bounds in every batch.
\end{proof}

\subsection{Return to the radial comparison}
\begin{lemma}[Loss at the refined scales]\label{lem:refined-loss}
With $p$ as in \cref{lem:decisions}, the clipped radial sum $P$
admits an interpolation across the marked times, starting above
$3h/4$ at $-A$ and tending to zero. On each interval of length $L$,
the interpolated pieces have length $o(L)$ and total downward
variation $o(h)$. In the band $[h/2,3h/4]$ outside these pieces
the derivative is at least $s/2$ almost everywhere except on a set
of length $o(L)$ and total variation $o(h)$.
\end{lemma}
\begin{proof}
For the chosen positive singleton use the open balls $B_t$ and
the functions $S(t),A(t),P(t)$ defined before \cref{lem:unmarked}.
Here $A(t)$ is the radial sum with the present $g$, and $A$ without
argument is the shorter scale length. On an unmarked block, with
$k=\lfloor t/A\rfloor$, the ball stays inside the level $k-m$
ancestor, and contains its positive level $k+3m$ descendant by
the diameter and separation estimates. If a level $k+m$ cell
is split, some $i\ne p$ satisfies
\[
 |t+\log d(p,i)|\leq 2e^{A-mA+B/10}\leq e^{-3B/4}
\]
by the reverse triangle inequality. These times have total length
$O(ne^{-3B/4})$ and $|P'|\leq 2sn$ almost everywhere. Otherwise
$S\geq0$. At $S=0$, all omitted level $k+3m$ descendants of the
ancestor are neutral. As in the proof of \cref{lem:unmarked},
\[
 A(t)\leq e^{-st}\!\!
 \sum_{i\in B_t\setminus\{p\},\,l\notin B_t}
 \epsilon_i\epsilon_l(d(p,l)^{-s}-d(i,l)^{-s}).
\]
Outside the ancestor $d(p,i)/d(p,l)\leq e^{-mA+B/10}$.
For an omitted neutral cell inside, its diameter is at most
$e^{-(k+3m)A+B/10}$, while distances to the ball exceed
$e^{-(k+m)A-B/10}$. Subtract the value at a representative as before.
By the mean value theorem these two contributions give
$P(t)\lesssim sn^2e^{-B/2}=o(h)$. Thus on unmarked nonsplit times
with $h/2\leq P(t)\leq3h/4$ we have $S\geq1$ and $P'\geq s/2$
almost everywhere. The split times cost $o(h)$ in total variation.

\paragraph{Crossing the marked intervals.}
Use the exponential kernel in the smoothing step. Put
$a=s^{-1}\log\Gamma(1+s)=O(1)$ and
\[
 Y(t)=s\int_{-\infty}^t e^{s(z-t)}(f_p(z+a)-1)\,dz-g e^{-st}.
\]
It is the average of $A(t-r)$ with density
$-\frac{d}{dr}\exp(-e^{r+a})$, by the same indicator integral as
before, since the exponential moment at $s$ is one.
By \eqref{eq:fine-initial-field},
\[
 Y(-A)=T-1-g e^{sA}+O(s B^5\sqrt n\,e^{-A+a})
       =h_0+o(h_0).
\]
In particular its clipping to $[0,1]$ is at least $h-o(h)$.
At every $t\geq0$ restricting the average to $|r|\leq B$ and
renormalizing costs $O(ne^{-B})$, including the exponential factor
on $g$. Thus the clipped value lies between the extrema of $P$
in this window up to that error.

Extend the marked intervals by $B$ at both ends and fill gaps of
length at most $2B$. Replace the left end of the first interval by
$-A$. In any interval of length $L$ these enlarged intervals have
total length $O(B^3)$ and count $O(B^2)$, even counting every
intersecting piece in full. Indeed the decision count per batch
is $O(B^2)$ and each contributes length $O(B)$ including adjacent
filled gaps. As $B^3=o(L)$ no connected piece can span an entire
batch, so a bounded number of neighboring batches suffice.

For each enlarged interval $[v,w]$, take a minimum of $P$ in the
left endpoint window and a maximum in the right one. For the initial
interval use instead the clipped $Y(-A)$ at $-A$ as left value.
Interpolate linearly between the chosen values, retaining $P$
elsewhere to the right of $-A$. The interpolated intervals cover
the marked times in order without overlap. As in \eqref{eq:passage-loss},
splitting the integral at $v$ and clipping bounds the downward
change on any part of such an interpolation by
\[
 O(ne^{-B})+2s(w-v)+s\int_{v+a}^{w+a}(-f_p(z))_+\,dz .
\]
We bound the sum of the field integrals over all pieces meeting
any interval of length $L$. They lie in a bounded number of batches,
apart from the initial stretch beginning at $-A+a$. The latter
stretch through $8A$ costs $O(\sqrt n\log B+A)$ by
\eqref{eq:fine-packing} for a single site and
\eqref{eq:fine-laplace-budget}. On the rest the contribution up to
the threshold $M(z)$ costs
\[
 O(B^3)+O\left(B^{-10}
 \left(B^3\sqrt n+\sqrt{B^3 n\log B}\right)\right)
\]
by \eqref{eq:fine-laplace-budget}. Significant values on $E$ cost
$O(\sqrt{B^3 B^{-40}n\log B})$ by \eqref{eq:fine-packing} and
\eqref{eq:fine-exception}. Off $E$, any remaining negative field
must occur in a short or alternative window, where the corresponding
$C_\nu$ pays for it. The chosen cost bound in the neighboring batches
is $O(\sqrt n\log B)$. In total the downward change from interpolated
pieces in any interval of length $L$ is at most
\[
 O(B^2 n e^{-B}+s B^3+s\sqrt n\log B)=o(h).
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:poisson-descent}]
Apply \cref{lem:refined-loss} to the assumed violation.
The interpolated function starts above $3h/4$ and tends to zero.
Between its last crossing of $3h/4$ before its first crossing of
$h/2$ and that latter crossing, a length at most $L$ is impossible
by the drop bound. For a longer interval the first $L$ units gain
at least $s(L-o(L))/2$ on the unmarked nonsplit portion outside
interpolation, with losses $o(h)$. This contradicts containment in
the crossing band and proves the theorem.
\end{proof}

\section{A lower bound in the plane}
\begin{theorem}[Planar lower bound]\label{thm:plane}
For planar sites without any separation assumption,
\[
 K_{\min}^{(2)}(s)\gtrsim s^{-3}/\log^2(1/s)
 \qquad(s\downarrow0).
\]
\end{theorem}

We prove the theorem in four steps. First we use the dimension-free
comparison on small sets to control the last slope of an energy
chord, even in an arbitrary exterior field. Second we construct a
compactly supported kernel whose integrated error relative to component
parity is linear in the number of sites. Its energy controls the Gaussian
field at separated points. Third we use the chord estimate to exclude
small positive components near a maximum of a smoothed Riesz potential.
Finally we show that the charge near a maximum forces growth on a
long annulus. This is incompatible with the asymptotic contribution
of a single isolated site.

\begin{table}[htbp]
\centering\small
\caption{Quantities used in the three lower bounds. The energy comparison
always uses intervals of length $1/s$. The letter $L$ in Section~6
denotes the much shorter length of a regular block.}
\begin{tabular}{@{}llll@{}}
\toprule
 & Section 4 & Section 5 & Section 6\\
\midrule
$B$ & $10\log(1/s)$ & $100\log(1/s)$ & $100\log(1/s)$\\
$L$ & $1/s$ & $1/s$ & $10^4B$\\
$m$ & --- & $\lceil B/(200\log B)\rceil$ & $s^{-2}/B$\\
Integral controlled & $J$ & $J$ & $\int W_F$\\
Upper bound up to constants & $n\log B+BT^2$ & $n\log B$ & $n$\\
\bottomrule
\end{tabular}
\end{table}
\subsection{Local energy comparisons}
\paragraph{The two profiles.}
Suppose along a sequence $s\downarrow0$ that $N=K_{\min}^{(2)}(s)$ satisfies
$s^3B^2N=o(1)$, where $B=100\log(1/s)$. Put
\[
 m=s^{-2}/B,\quad a=1000sB,\quad
 \lambda=s(\log B)^2,\quad \beta=sB^{10},
\]
\[
 b=\left(s^3 B^2N+(\log B)^2/\sqrt B\right)^{1/10}.
\]
Write $\delta=n\bmod2$, let $T$ be the total charge, and let $G_*$
be four times the gain to a best central cut. At diameter $D$ we seek
\begin{equation}\label{eq:plane-profile}
 G_*\geq D^{-s}\big[(1-a)(T^2-\delta)-b'(T-\delta)\big],
 \qquad 2\leq T\leq m ,
\end{equation}
first for arbitrary Euclidean configurations on at most $m$ sites
and then for planar configurations on at most $N$ sites. The penalty
$b'$ depends on the range as follows.
\[
 \begin{array}{c|c|c}
 &\text{size}&\text{penalty}\\\hline
 \text{Euclidean}& n\leq m& b_n=\lambda\sqrt n+\beta\\
 \text{planar}& n\leq N& b
 \end{array}
\]
Here $b_m=o(b)$ and $b=o(1)$.
In either range suppose there is a violation, choose the least $n$
and then the least $T$, and take a maximizing cut at this charge.
Normalize $D=1$. Every proper subsystem is universally convex by
the case $T=2$ and the hereditary criterion. Its central cut therefore
maximizes among all sizes by the self-dual potential. Every change
from $T$ to $T-2$ gains strictly less than
\begin{equation}\label{eq:plane-g}
 g=(1-a)(T-1)-b'/2.
\end{equation}
Indeed subtract the bounds at the two charges, using the trivial
bound at $\delta$. In particular this holds on reversing any subset
of charge one.

Put $B=100\log(1/s)$, and let $\mathcal P_z$ be the components of
edges of length at most $e^{-z}$. They have diameters at most
$ne^{-z}$ and mutual distances greater than $e^{-z}$. Use
\[
 K_z(x,y)=\exp(-e^{2z}|x-y|^2),\quad
 V_D(z)=\sum_{i,j\in D}\epsilon_i\epsilon_j K_z(x_i,x_j),\quad
 V(z)=V_X(z),
\]
where $X$ is the whole site set. These are squared norms since the
Gaussian is a Gram kernel by expansion of the exponential of the
inner product. Write $P_{\rm odd}(z)$ for the number of odd components in
$\mathcal P_z$. Define
\begin{equation}\label{eq:plane-global-budget}
 J=\sup_{t\geq-20B}\int_t^{t+1/s}(V(z)-P_{\rm odd}(z))_+\,dz
  .
\end{equation}
\begin{lemma}[Energy comparison in the two ranges]\label{lem:plane-budget}
For the least violation in the small Euclidean range, and for the
least planar violation once the small profile holds,
\begin{equation}\label{eq:explicit-plane-budget}
 J\lesssim n\log B
\end{equation}
with $J$ as in \eqref{eq:plane-global-budget}.
\end{lemma}
\begin{proof}
We adapt the proof of \cref{lem:refined}. It uses only
$G_*\leq(1-a)(T^2-\delta)$ on the word in question and the
profiles on proper cells. Indeed for the merged cells of that proof
$Q=\sum_C(q_C^2-p_C)\lesssim sJ+sBn$. In the Euclidean range
the internal error term is bounded by
$R\lesssim (a+\beta)Q+\lambda\sqrt{nQ}$ using
$\sum_{q_C\geq2}\sqrt{|C|}\,q_C\leq\sqrt{2nQ}$.
In the planar range use the proved small profile on cells of size
at most $m$. There are at most $n/m$ larger cells. For charges
above $m$ use the high-imbalance bound as before, since the
proper subsystems have central optima by the hereditary criterion.
Thus
\[
 R\lesssim (a+\beta)Q+(\lambda+b/\sqrt m)\sqrt{nQ}
             +\mathbf1_{\{\max_C q_C>m\}}(sn/m)Q .
\]
Here $sn/m=o(1)$, and if the indicator occurs then
$Q\gtrsim m^2\gg sBn$, whence $Q=O(sJ)$. Since
$(a+\beta)B=o(1)$ and $(\lambda+b/\sqrt m)\sqrt{B/s}=o(1)$,
we obtain $R/s=o(1)(n+J)$ in both cases. The coarse payment
uses $(c_s/s)e^{-20sB}\geq1-a$. All collapse and tail errors in
that comparison remain negligible for $n\leq s^{-3}$, in particular
$n^4e^{-B}\leq s^{88}$. The integrated parity and paired
representative estimates there give \eqref{eq:explicit-plane-budget}.
\end{proof}

\begin{lemma}[Transfer with few sites]\label{lem:small-transfer}
The Euclidean profile in \eqref{eq:plane-profile} holds for $n\leq m$.
For any signed configuration of diameter one in this range with
$T\geq2$ and $G_*\leq(1-a)(T^2-\delta)$, some subset of charge
one has reversal gain at least
\begin{equation}\label{eq:explicit-plane-transfer}
 (1-a)(T-1)-b_n/2.
\end{equation}
\end{lemma}
\begin{proof}
First take the least violation in the Euclidean range. Apply
\cref{lem:plane-budget} and suppose all such gains are smaller.
In the descent of Section~5 keep
the shorter interval length $A=200\log B$ and use
$h_0=a(T-1)+b_n/2$, $h=\min(h_0,1/2)$. At the initial time $-A$
the error is $O(sAT+s B^5\sqrt n\,e^{-A})=o(h_0)$. The nested
partition and crossing estimates after the Gaussian budget use
only the upper bound on charge-one gains and $n\leq s^{-2}$.
Their loss on each interval of length $1/s$ is
$O(B^2ne^{-B}+sB^3+s\sqrt n\log B)=o(h)$, a contradiction.
This proves the small profile by minimality. With the profile
now available, the same argument proves \eqref{eq:explicit-plane-transfer}
for \emph{every} unit-diameter word on at most $m$ sites with
$T\geq2$ and $G_*\leq(1-a)(T^2-\delta)$.
\end{proof}

The next comparison lets us freeze every occupation outside a small
set. The resulting site energies can be arbitrary. The error appears
only once, however far apart the two particle counts are.
\begin{lemma}[Last slope of a chord]\label{lem:chord}
On $d\leq m$ sites of diameter at most $D>0$, with arbitrary
one-body potential, write
$f_l=E_l-(1-a)D^{-s}\binom l2$. For any $i<j$ we claim
\begin{equation}\label{eq:explicit-plane-chord}
 2(E_j-E_{j-1})\geq
 \frac{2(E_j-E_i)}{j-i}+
 D^{-s}\big[(1-a)(j-i-1)-b_d\big].
\end{equation}
\end{lemma}
\begin{proof}
Choose $i'\in[i,j)$ maximizing
$\sigma=(f_j-f_{i'})/(j-i')$ over integer indices.
For $i'=j-1$ the result follows at once. Otherwise set
$k=j-i'\geq2$, $l=\lfloor(i'+j)/2\rfloor$,
$h=\lceil(i'+j)/2\rceil$. Maximality gives
\[
 f_{i'+1}-f_{i'}\geq\sigma,\qquad
 f_l+f_h\geq f_{i'}+f_j .
\]
Split the symmetric difference of minimizers at $i',j$ by their
original memberships, giving positive signs to the larger word's
exclusive sites. Its total charge is $k$. Resplitting by a central
cut decreases the sum of energies by the cut gain, as in
\cref{thm:cut-criterion}. Thus on this difference, of
diameter $D'\leq D$ and parity $\delta'=k\bmod 2$,
\[
 G_*\leq 4(E_{i'}+E_j-E_l-E_h)
 \leq (1-a)D^{-s}(k^2-\delta')
 \leq (1-a)(D')^{-s}(k^2-\delta').
\]
Apply \eqref{eq:explicit-plane-transfer} after normalization.
Its bracket is positive, so the gain is at least
$D^{-s}[(1-a)(k-1)-b_d/2]$. This resplit produces counts
$i'+1,j-1$, giving
$f_j-f_{j-1}\geq f_{i'+1}-f_{i'}-D^{-s}b_d/2$.
Since $\sigma\geq(f_j-f_i)/(j-i)$ this proves
\eqref{eq:explicit-plane-chord}.
\end{proof}

\subsection{A compact kernel and a linear integral estimate}
Consider a first violation in the planar range. Thus the small
profile is available and the original cut maximizes at its charge.
A compactly supported kernel makes
the components at its own scale exactly orthogonal. We choose its
Fourier density to control Gaussian fields even at points outside
the configuration. Constants in this argument use the dimension two.

\paragraph{Choice of kernel.}
Let $\psi$ be a nonzero, nonnegative, smooth radial function supported
in the disk of radius $1/2$, normalized to have $L^2$ norm one. Set
\[
 F(x)=\int_0^\infty 2e^{-2h}(\psi*\psi)(e^h x)\,dh,\qquad
 \mathcal K_z(x,y)=F(e^z(x-y)).
\]
Then $0\leq F\leq1$, $F(0)=1$, and $F$ vanishes outside the unit
disk. Its Gram distance is $O(|x-y|^{1/2})$ at scale zero by the
Lipschitz bound obtained by integrating $O(e^h)$.
With transform convention $\widehat\psi(\xi)=
\int e^{-\mathrm i x\cdot\xi}\psi(x)\,dx$, one has
\[
 \widehat F(\xi)=\int_0^\infty 2e^{-4h}
        |\widehat\psi(e^{-h}\xi)|^2\,dh
 \asymp (1+|\xi|)^{-4}.
\]
Indeed $\widehat\psi$ is bounded below near zero and decays faster
than every inverse power by integration by parts. Split the integral
at $\log_+|\xi|$ for the upper estimate and use the tail a fixed
distance beyond that split for the lower estimate. Replacing
$\psi*\psi$ by $e^{-|x|^2}$ gives the same two bounds by the
Gaussian transform. Thus in positive semidefinite order on any
finite set,
\begin{equation}\label{eq:plane-compact-order}
 \mathcal K_z\preceq C\int_0^\infty 2e^{-2h}K_{z+h}\,dh .
\end{equation}
This follows by integrating the squared modulus of a finite
exponential sum against the two spectral densities.

Write $V_D^F$ for the signed quadratic form on $D$ with this kernel,
$V^F=V_X^F$, and put
\[
 W_F(z)=\sum_{D\in\mathcal P_z}(V_D^F(z)-1)_+ .
\]
\begin{lemma}[Parity for the compact kernel]\label{lem:compact-parity}
There is a nonnegative function $E_F$ with
$\int_{\mathbb R} E_F(z)\,dz=O(n)$ such that
\begin{equation}\label{eq:plane-compact-parity}
 (P_{\rm odd}(z)-V^F(z))_+\leq E_F(z),\qquad
 W_F(z)\leq(V^F(z)-P_{\rm odd}(z))_+ +E_F(z).
\end{equation}
\end{lemma}
\begin{proof}
Indeed $V^F=\sum_D V_D^F$ exactly. For each odd $D$ the Gram
triangle inequality gives
\[
 (1-V_D^F)_+\leq C\min\left(1,e^{z/2}
        \min_{p\in D}\sum_{i\in D}\sqrt{d(p,i)}\right).
\]
Take the sum of these bounds as $E_F$.
Apply the component-tree calculation in
the proof of \cref{lem:parity} with distances $\sqrt d$,
scale $z/2$ and shift zero. These distances are metric and give
the same tree, so integrating costs only a factor two.
\end{proof}
\begin{lemma}[Point evaluation]\label{lem:point-eval}
Uniformly in the evaluation point $x$,
\begin{equation}\label{eq:plane-compact-evaluation}
 \left|\sum_i\epsilon_i K_z(x,x_i)\right|
 \leq C(1+\sqrt{W_F(z)}).
\end{equation}
Moreover, at any finite set of
evaluation points mutually separated by at least $e^{-z}$,
\[
 \sum_x\left(\left|\sum_i\epsilon_i K_z(x,x_i)\right|-C\right)_+^2
 \lesssim W_F(z).
\]
\end{lemma}
\begin{proof}
In coordinates $y_i=e^z(x_i-x)$, for a smooth compactly supported
function $f$ the lower spectral bound and Cauchy--Schwarz give
\[
 \left|\sum_{i\in D}\epsilon_i f(y_i)\right|
 \lesssim \sqrt{V_D^F(z)}
       \left(\int (1+|\xi|)^4|\widehat f(\xi)|^2\,d\xi\right)^{1/2}.
\]
Partition $e^{-|y|^2}$ by smooth translates on the integer lattice,
each supported on a disk of radius two. Such a partition is obtained
by dividing translates of a bump positive on the unit disk by
their sum. Each disk meets a bounded number of components by
unit separation and area comparison. The displayed Fourier norms
are summable over translates by Plancherel applied to derivatives
through order two and Gaussian decay. Now $V_D^F\leq1+W_F$
proves \eqref{eq:plane-compact-evaluation}.

To see this without counting a large component repeatedly, use
duality on each $D$. For any translates of the same localized
Gaussian piece with unit-separated centers in scaled coordinates,
the sum of squares of its evaluations against the signed measure
on $D$ is at most $C V_D^F$ times its squared Fourier norm above.
Indeed apply the single-function estimate to a linear combination
of the translates with squared coefficients summing to one. The
squared norm of this combination is bounded by a constant times
the squared norm of the piece, by bounded overlap for every
derivative through order two. Components with $V_D^F\leq2$ contribute
only a bounded amount at each center by the preceding pointwise
proof. For the other components use bounded overlap at each center
and $\sum_{V_D^F>2} V_D^F\leq2W_F$ for each lattice piece. Sum their
bounds in the Euclidean norm over centers using the same summable
Fourier norms.
\end{proof}

\begin{lemma}[Linear integral estimate]\label{lem:linear}
For a least violation in the planar range,
\begin{equation}\label{eq:plane-compact-budget}
 \sup_{t\geq-20B}\int_t^{t+1/s}W_F(z)\,dz\lesssim n .
\end{equation}

\end{lemma}
\begin{proof}
We will use \cref{lem:plane-budget} to choose a boundary, and
\cref{lem:compact-parity} to remove the logarithmic loss.
Take the same Poisson boundary $v\in[t+2/s,t+3/s]$ and good
preliminary cells as in the global Gaussian proof. Write $Z_F(h)$
for the sum of compact energies of the nonstable preliminary
cells at $v+h$. For $-5B\leq h\leq B$ we have
\[
 \mathbb E[\mathbf1_{\rm good} Z_F(h)]\lesssim sJ+sB^2 n .
\]
Indeed use \eqref{eq:plane-compact-order} on just these cells.
For shifts $0\leq r\leq B$ the Gaussian comparison for $Z(h+r)$
in the proof of \eqref{eq:boundary-charge} applies
through $h+r=2B$. The combined Gaussian shift is bounded by $3B$
outside the same exceptional event, and stable cells still collapse
with error $O(n^4e^{-16B})$. The remaining shifts cost at most
$n^2e^{-2B}$. Thus a good boundary exists with
\[
 Q_0+B^{-1}\int_{-5B}^B Z_F(h)\,dh\lesssim sJ+sB^2 n
\]
using the preliminary charge bound there. Above $v+B$ the
expected integral of the compact kernel over separated ordered
pairs, with weight $e^{s(z-v)}$, is $O(n^2e^{-(1-s)B})$ by
its support and the Poisson separation probability. Require this
integral to be at most one at the chosen boundary as well.

Merge close pairs of odd cells and use the greedy orientations
as in \cref{lem:gauss-excess}. The internal deficit
estimate preceding \eqref{eq:explicit-plane-transfer} still gives $R/s=o(n)$, even with
$Q\lesssim sJ+sB^2n$. Indeed the terms linear in $Q$ have
coefficients $O(sB^{10})$ except above the charge cutoff, which
cannot occur since $sB^2n=o(m^2)$ and $J\lesssim n\log B$.
The square-root terms after division by $s$ cost at most
$O((\lambda+b/\sqrt m)Bn/\sqrt s)=o(n)$.

Since $c_s^F/s=1+O(s)$ below, $(c_s^F/s)e^{-5sB}\leq e^{-4sB}$ for small $s$.
The Riesz representation now has kernel $\mathcal K_z$ and coefficient
\[
 c_s^F=\left(\int_0^\infty r^{s-1}F(r)\,dr\right)^{-1}
      =s(1+O(s)),
\]
using the radial profile, compact support and Lipschitz bound.
Below $-20B$ the constant kernel still pays the upper bound on
the total gain, since $(c_s^F/s)e^{-20sB}\geq1-a$.
Below $v-5B$ the diameter of each terminal cell is at most
$e^{-v+4B}$, so collapse costs $O(n^2e^{z-v+4B})$ and the internal
gain still pays the constant part of the removed internal difference.
Between $v-5B$ and $v+B$ stable cells are separated, and the original
cross energy is bounded below by $-2Z_F(z-v)$ by positivity and
the pair merges. The expected comparator cross energy is nonpositive
up to negligible errors. Indeed below $v-2B$ collapse the remaining
paired odd cells, of diameter at most $e^{-v+B}$, and use $F\geq0$.
Above $v-2B$ the retained pairs have representative distance
greater than $e^{-v+3B}$, so their cross terms vanish. Consequently
the budget for the comparison with the expected compact energy
$V^{F\prime}$ is
\[
 \int_{-20B}^{v-5B}e^{s(z-v)}(V^F(z)-V^{F\prime}(z))\,dz
 \lesssim R/s+B(sJ+sB^2n)+1=O(n).
\]
All accumulated collapse errors here are negligible since
$n\leq s^{-3}$ and $e^{-B}=s^{100}$.

The greedy tree walk bounding the integrated excess of the comparator
over $P_{\rm odd}(z)$ still costs $O(n)$. Restoring removed pairs is harmless
because $F\leq1$, and a processed pair of length $d\leq e^{-z}$
costs $2(1-F(e^z d))=O(e^z d)$, integrable with a constant bound
per pair. The excess of the number of unprocessed endpoints over
parity is unchanged. Thus \eqref{eq:plane-compact-parity} and the
weight lower bound $e^{-3}$ on $[t,t+1/s]$ imply
\eqref{eq:plane-compact-budget}.
\end{proof}

\subsection{Excluding small positive components}
Call a component positive when its charge is strictly positive.
Write $F_z(y)=\sum_i\epsilon_i K_z(y,x_i)$. By the simultaneous
evaluation bound, whenever test points are separated by at least
$e^{-z}$ and satisfy $|F_z(p)|>2C$, we have
\begin{equation}\label{eq:explicit-plane-packing}
 \sum_p |F_z(p)|^2\lesssim W_F(z).
\end{equation}
Use $c_s=s/\Gamma(1+s/2)$.
For a center $p$ which is a site, put
\[
 A_p(t)=\sum_i\epsilon_i\min\{1,(e^t|x_i-p|)^{-s}\}
              -g e^{-st}-1,\qquad [y]=\min(1,y_+),
\]
using one at $p$ in the sum. Its smooth version is
\[
 Y_p(t)=c_s e^{-st}\int_{-\infty}^{t+\gamma} e^{sz}
       \sum_i\epsilon_i K_z(p,x_i)\,dz-g e^{-st}-1,\qquad
 \gamma=s^{-1}\log\Gamma(1+s/2)=O(1).
\]
Equivalently $Y_p(t)$ averages $A_p(t-r)$ against the density
$-\frac{d}{dr}\exp(-e^{2(r+\gamma)})$. This follows by averaging
the ball indicators before integrating and using the exponential
moment $e^{-s\gamma}\Gamma(1+s/2)=1$. For $t\geq-10B$, discarding
$|r|>B$ and renormalizing costs $O(s^{30})$ by the exponential left
tail and superexponential right tail, also with the factor $e^{sr}$.
In particular $[Y_p(t)]$ lies between the extrema of $[A_p]$
on $[t-B,t+B]$ up to this error.

\paragraph{Regular blocks.}
Take $L=10^4B$, $k=\lceil\log_2(4n)\rceil$ and
$W_*=b^4/(s^2 B)$. For a block beginning at $t$ let
\[
 v_j=t+200L+17jB,\quad I_j=[v_j+2B,v_j+19B],
 \qquad I_{-1}=[t-250L,v_0+2B] .
\]
Use the blocks $[t,t+L]$ starting at $t=0,L,2L,\ldots$.
For regularity require that every component at $t-100L$ has at
most one descendant larger than $m$ at $t+100L$. Also require $t\geq300L$ and
\[
 \int_{I_{-1}} W_F+
 \sum_{j=0}^{k}2^{-j/2}\int_{I_j}W_F\leq W_* .
\]
\begin{lemma}[Length of the irregular blocks]\label{lem:irregular}
On every interval of length $1/s$ the intersecting irregular
blocks have total length
\[
 O(L+Ln/m+Ln/W_*)=o(b/s).
\]
\end{lemma}
\begin{proof}
Indeed for each fixed shift separately the windows overlap a
bounded number of times, their union lying in an interval of
length $1/s+O(B)$ for that shift. Sum the geometric weights
after \eqref{eq:plane-compact-budget}.
For the size test, the tree
restricted to nodes of size greater than $m$ has at most $n/m$
leaves, hence at most $n/m$ branching nodes after suppressing unary
nodes. Each branching affects $O(1)$ blocks since the levels differ
by $200L$. Here $sLn/m=O(s^3B^2 N)=o(b)$.

For the last term use $sLn/W_*=O(s^3 B^2 N/b^4)=o(b)$.
\end{proof}

Let $U_t$ be the signed potential of the sites smoothed with
$\pi^{-1}e^{2t}\exp(-e^{2t}|x|^2)$ and $M_t$ its maximum. It tends
to zero at spatial infinity and is positive somewhere by the
positive total charge. The Gaussian semigroup implies $M_t$ is
nondecreasing. Explicit integration of the Gaussian mixture gives
\[
 U_t(x)=c_s\int_{-\infty}^t e^{sz}(1-e^{2(z-t)})^{-s/2}
               \sum_i\epsilon_i K_z(x,x_i)\,dz .
\]
Indeed convolution at original level $v$ gives the factor
$(1+e^{2(v-t)})^{-1}$ and the new level
$z=v-\tfrac12\log(1+e^{2(v-t)})$, whose derivative is that factor.

\begin{lemma}[Comparison near a maximum]\label{lem:plateau}
For a regular block, if $|x-y|\leq e^{110L-t}$ and
$t-120L\leq v\leq t+14B$, then
\begin{equation}\label{eq:plane-plateau}
 \left|e^{-st}U_t(x)-c_s e^{-st}\int_{-\infty}^{v+\gamma}
       e^{sz}\sum_i\epsilon_i K_z(y,x_i)\,dz\right|=o(b).
\end{equation}
\end{lemma}
\begin{proof}
Below $t-150L$ use the Gaussian Lipschitz bound and exponential
closeness of the extra factor to one, with total error $O(s^{20})$.
On the rest apply \eqref{eq:plane-compact-evaluation} and
Cauchy--Schwarz on $I_{-1}$. The square of the extra factor has
integral $O(B)$ since $L=10^4B$ and $s$ is small. Hence the error
is $O(sB+s\sqrt{BW_*})=o(b)$.
\end{proof}

\begin{lemma}[Exclusion of small positive components]\label{lem:exclusion}
Suppose the block starting at $t$ is regular and
\begin{equation}\label{eq:plane-high}
 e^{-st}(U_t(x)-g)\geq1+b/10.
\end{equation}
Then any positive component $D$ at $t+100L$ with a point
within $e^{105L-t}$ of $x$ has size greater than $m$.
\end{lemma}
\begin{proof}
We locate a small descendant whose exterior can be held fixed
and apply the chord estimate inside it.

\paragraph{Choosing a path.}
Suppose \eqref{eq:plane-high} holds on a regular block and there
is a positive component at $t+100L$ of size at most $m$ meeting
the ball of radius $e^{105L-t}$ about $x$. Start at any positive
descendant at $v_0$. At stage $j$ in a positive component at
$v_j$, if at least two descendants at $v_j+12B$ are positive,
choose two and fix one positive descendant of each at $v_{j+1}$.
If just one is positive but it has at least two positive
descendants at $v_{j+1}$, choose two of those. In either case
continue to one of the two destinations by a fair coin. Otherwise
stop. Distinct nodes at depth $j$ are disjoint, each reached
with probability $2^{-j}$, so the probability of reaching depth
$k$ is at most $n2^{-k}\leq1/4$.

At each visited node $A$ of depth $j<k$ pay
$\int_{I_j}\max_{p\in A}|F_z(p)|\,dz$, including the stopping
node. At fixed $z\in I_j$ the maximizing sites in distinct nodes
are farther apart than $Be^{-z}$. By \eqref{eq:explicit-plane-packing}
and Cauchy--Schwarz, the expected total payment is at most
\[
 O\left(kB+\sqrt B\sum_{j<k}2^{-j/2}
                       \sqrt{\int_{I_j}W_F}\right)
 =O(B^2+\sqrt{BW_*}).
\]
Here the squared probabilities sum to at most $2^{-j}$ at depth
$j$. Thus some path stops before $k$ with payment bounded by a
constant times this estimate. Write $v=v_j$ at stopping, $A$ for
the last node and $Q$ for the charge of its unique positive
descendant at $v+12B$. For $v+13B\leq z\leq v+15B$ evaluate
$F_z$ at a site of that descendant's unique positive descendant
at $v+17B$. The exterior of the group at $v+12B$ is negligible,
and collapsing its descendants at $v+17B$ shows the field is
at least $Q-O(s^{20})$ since only negative charges are attenuated.
Consequently
\[
 Q\lesssim B+\sqrt{W_*/B},\qquad sBQ=o(b).
\]

Put $u=v+4B$ and let $C$ be the component at $u$ containing
that positive descendant at $v+12B$. Its charge $q$ is between
one and $Q$. For any $p\in C$ we have
\begin{equation}\label{eq:explicit-plane-high}
 Y_p(u-2B)\geq b/20 .
\end{equation}
Indeed compare $e^{-st}U_t(x)$ with
$c_s e^{-st}\int_{-\infty}^{u-2B+\gamma}e^{sz}F_z(p)\,dz$
as in \eqref{eq:plane-plateau}. Below $t-150L$ the same
Lipschitz estimate applies since $|p-x|\leq e^{110L-t}$.
On $I_{-1}$ the uniform field bound and the square integral
of the smoothing factor cost $O(sB+s\sqrt{BW_*})$. The
remaining integral is covered by the paid windows, since $p$
belongs to every visited node and $\gamma=O(1)$. The total error
is $O(sB^2+s\sqrt{BW_*})=o(b)$. Subtract $e^{-st}g$ and use
$e^{s(u-2B-t)}=1+O(sB^2)$ to obtain \eqref{eq:explicit-plane-high}.

\paragraph{The exterior fixed.}
Write $G(C)$ for the gain upon reversing $C$. With all exterior
signs fixed use the energy $-\operatorname{cut}/2$ up to an
additive constant, taking positive signs as occupied. This has
the original pair weights on $C$ and a fixed one-body potential.
The current word minimizes at $j=(|C|+q)/2$ by global optimality
at $T$. At $i=j-q$ the reversed word is a trial, so
$2(E_j-E_i)\geq G(C)$. By \eqref{eq:explicit-plane-chord}
with $D=ne^{-u}$, the best gain reducing $j$ by one is at least
\[
 G(C)/q+e^{su}(q-1)-o(b)e^{su},
\]
since $(a+s\log n)q=o(b)$ and $b_m=o(b)$. For $q=1$
the trial alone suffices.

For $w\in[u-3B,u-B]$ we have uniformly
\[
 e^{-sw}G(C)/q+q-1
 =A_p(w)+g e^{-sw}+o(b).
\]
Indeed all of $C$ lies inside the cap, giving its exact contribution
$q$. Outside $A$ the distances exceed $e^{-v}$, so replacing
internal endpoints by $p$ in the scaled cross gain costs at most
$O(sn^3e^{-4B})$. Within $A$ collapse descendants at $v+12B$
for both kernels, using cross separation at $u$ and the Lipschitz
bound for the cap, at cost $O(sn^3e^{-8B})$. Those in $A\setminus C$
have nonpositive charges with absolute sum $q-\operatorname{charge}(A)
\leq q$. Inside $C$ the absolute sum is at most $2Q$. On these
near pairs the scaled cross kernel and the cap are $1+O(sB)$,
by separation and the diameter bound on $A$. The constant terms
agree after division by $q$, and the error is $O(sBQ)=o(b)$.
The best gain is strictly less than $g$ by \eqref{eq:plane-g}.
Since $e^{s(u-w)}\geq1$, the two bounds give $A_p(w)\leq o(b)$.
Averaging as in the definition of $Y_p$ contradicts
\eqref{eq:explicit-plane-high}. This proves the small-group
exclusion.
\end{proof}

\subsection{Growth on a regular block}

Put $Z_t=e^{-st}(M_t-g)$. We now derive a lower bound for
$M_{t+L}-M_t$. The key is to rule out an entire annulus on which
the enclosed charge remains one.
\begin{lemma}[Increase of the maximum]\label{lem:increase}
On every regular block with
$Z_t\geq1+b/5$ one has
\begin{equation}\label{eq:plane-growth-step}
 e^{-st}(M_{t+L}-M_t)\geq 1.5sL .
\end{equation}
\end{lemma}
\begin{proof}
For this step measure positions in units of $e^{-t}$ and multiply
potentials by $e^{-st}$. Write $X_i=e^t x_i$. The density used at
the start is then $\pi^{-1}\exp(-|x|^2)$ and at the end it has
length parameter $e^{-L}$.

\paragraph{Finding a positive component.}
Collapse components at $t+5B$ to representatives and truncate the
initial Gaussian at radius $s^{-5}$, renormalizing it. The resulting
potential differs uniformly from the initial one by $O(s^{20})$.
Indeed a displacement at most $ne^{-5B}$ costs $O(ne^{-5B})$ per
site by differentiating the smooth density against the locally
integrable kernel. For the tails use the supremum of the discarded
density on a unit disk about the evaluation point and its integral
elsewhere. Both are superpolynomially small.

The modified potential attains its positive maximum in a closed
disk of a positive charge. Here is the maximum principle argument.
For the compact bounded signed density $\mu$ put
$U(x,h)=\int (|x-y|^2+h^2)^{-s/2}\mu(y)\,dy$. It is continuous
to height zero by local integrability and tends to zero at infinity.
It satisfies $\Delta_x U+U_{hh}+(s-1)h^{-1}U_h=0$ at positive height.
The strong maximum principle gives $U<M$ there, where $M>0$ is
the boundary maximum. Thus $\sup_x U(x,1)\leq M-\beta$ for some
$0<\beta<M$. Comparison in $0<h<1$ with $M-\beta h^{2-s}$ gives
$U\leq M-\beta h^{2-s}$. Both comparisons follow by truncation,
using continuity at the bottom. Outside the closed positive disks
$U(x,0)-U(x,h)\leq O_x(h^2)$ since negative sources only reduce
the difference. This excludes a maximizer there.

Write $x$ for this maximizer in scaled coordinates. In original
coordinates $e^{-t}x$ satisfies \eqref{eq:plane-high}. Within the
component at $t-100L$ of the resulting positive group at $t+5B$,
every positive descendant at $t+100L$ must have size greater than
$m$ by the small-group exclusion and the diameter bound.
There is exactly one, by regularity and positivity of the group
at $t+5B$. Translate the scaled coordinates so a site $p$ of this
unique positive descendant is the origin. Then $|x|\leq2s^{-5}$.

\paragraph{Integer flux.}
Collapse the groups at $t+100L$ to representatives, taking $p$
for its own group. Let $Q(R)$ be the sum of their charges at
distance strictly less than $R$ from zero. It is nonincreasing
on $0<R<e^{90L}$ since all the other groups there are nonpositive.
Moreover $Q(e^{-10B})\geq1$ since the ball stays inside the group
at $t+5B$ and omits only nonpositive descendants of that group.
Throughout $e^{-40L}\leq R\leq e^{40L}$,
\begin{equation}\label{eq:plane-Q}
 |Q(R)|\lesssim 1+\sqrt{W_*/B}=o(1/(sB)).
\end{equation}
Indeed the field $\sum_i\epsilon_i K_{t+v}(p,x_i)$, here with
$p$ in original coordinates, changes negligibly on collapse for
$|v|\leq50L$. Choose one $v$ on each side of $-\log R$ at offsets
between $2B$ and $3B$ with $W_F(t+v)\leq 2W_*/B$ by regularity.
The narrower Gaussian almost vanishes outside $R$, and inside it
can only attenuate negative contributions away from zero. Its
field is at least $Q(R)-O(s^{20})$. The broader Gaussian equals
one up to $O(e^{-4B})$ inside $R$, and outside it can only add
negative contributions up to negligible tails. Apply
\eqref{eq:plane-compact-evaluation} to these two inequalities.

In fact $Q(e^{-18B})\geq2$. Otherwise it equals one throughout
the intervening annulus from $e^{-18B}$ to $e^{-10B}$. Every
group there is neutral. Choose a cutoff in
$[e^{-14B},2e^{-14B}]$ at distance at least $e^{-16B}$ from
all representative radii, possible since $ne^{-16B}\ll e^{-14B}$.
Reverse the union of groups inside this cutoff. It has charge one.
Its gain in scaled units is
\[
 \sum_{|X_i|\geq e^{-10B}}\epsilon_i |X_i|^{-s}+O(s^{10}),
\]
where the displayed cutoff is taken on representatives, with
weights evaluated at the sites. Indeed these far charges see all
reversed sites within relative error $O(e^{-4B})$. For every omitted
neutral group subtract its value at a representative against each
reversed site. The error is negligible by the diameter $ne^{-100L}$,
the cutoff separation and the mean value theorem. The same formula
holds for $e^{s(v-t)}A_p(v)+g e^{-st}$ for $|v-t-14B|\leq B$,
with an $O(s^{10})$ error. Indeed in the capped sum neutral groups
in the annulus cancel by the Lipschitz bound for the cap and the
inner charge is exactly one. Thus $A_p(v)\leq O(s^{10})$ there
by \eqref{eq:plane-g}. Averaging gives $Y_p(t+14B)\leq O(s^{10})$,
contradicting \eqref{eq:plane-plateau} and \eqref{eq:plane-high}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{output/public/figures/riesz_annulus.png}
\caption{Radii in the rescaled coordinates of \cref{lem:increase}.
Inward distance on the horizontal axis is $\ell/L=-\log|y|/L$.
The two annuli meet at $\ell=L/20$. The charge bound gives a mean
deficit at that circle. Harmonic comparison carries it to the
averaging region near $\ell=0$. The radial sketch is schematic.}
\label{fig:annulus}
\end{figure}
\paragraph{Logarithmic comparison.}
Write $F$ for the scaled potential at the end of the block and
$\mathcal M=e^{-st}M_{t+L}$. On
\[
 e^{-L+2B}\leq |y|\leq e^{10L}
\]
we approximate $F$ uniformly to $o(sL)$.
The preceding fine collapse costs $O(n^2 e^{2L-100L})$ by scaling
the smooth-density gradient bound. Sources at radii at least $e^{40L}$
contribute a constant up to $o(sL)$ by the mean value theorem,
and all sources at radii strictly below $e^{-40L}$ may be gathered at zero with
negligible error. For the far estimate one may first truncate the
Gaussian displacements at $e^{-L+B}$ with a superpolynomially
small error. The remaining measure, including the gathered charge,
has total variation $O(1+\sqrt{W_*/B})$ by \eqref{eq:plane-Q}
and the common negative sign outside zero. Replace its kernel by
$1-s\log|y|$ before smoothing. The uniform error is
$O(s^2(1+L^2)(1+\sqrt{W_*/B}))=o(sL)$. Indeed the Taylor remainder at
distance $d$ is at most
$Cs^2(\log d)^2(1+d^{-s})$. Its expectation before the factor
$Cs^2$ is $O(1+L^2)$ by scaling the Gaussian to unit width,
integrating the singularity on the unit disk with bounded density
and using the Gaussian tail. All scaled center distances are at
most $2e^{41L}$ and $sL=o(1)$.

Use a radially truncated Gaussian of displacement at most
$e^{-L+B}$ for the logarithmic terms, again with negligible error.
Denote the resulting approximation by $F_0$.
The function $\mathcal M-F_0$ is superharmonic on
$e^{-L/20}\leq |y|\leq e^{10L}$, since the positive charge is
confined inside the inner circle and $\Delta\log|y|=2\pi\delta_0$.
It is bounded below there by $-o(sL)$. Write $\overline F_0(\ell)$
for the mean of $F_0$ on $|y|=e^{-\ell}$.
The angular mean of $\log|y-z|$ is $\log\max(|y|,|z|)$ by the
harmonic mean-value formula and continuity. Thus
\[
 \overline F_0'(\ell)\geq 2s
 \qquad (L/20\leq\ell\leq L-2B)
\]
almost everywhere, since even allowing the displacements the
enclosed charge is at least $Q(e^{-18B})$. Consequently the mean
deficit on the inner circle of the superharmonic annulus is at
least $2s(19L/20-2B)-o(sL)$.

For $|\log|y||\leq B$ this implies
$\mathcal M-F(y)\geq1.7sL$. Indeed interpolate harmonically from
the inner boundary and the constant lower bound on the outer one.
After adding $o(sL)$ to make both data nonnegative, the inner
harmonic measure has density relative to uniform angular measure
at least
\[
 \frac{10L-\log|y|}{10L+L/20}-O(e^{-L/20+B}) .
\]
In logarithmic polar coordinates this follows by separation of
variables. The nonconstant modes of order $j\geq1$ have multipliers
$\sinh(j(10L-\log|y|))/\sinh(j(10L+L/20))$, summable with the
stated error. This proves the asserted deficit by the minimum
principle. The starting potential at $x$ is exactly the average
of $F$ against the Gaussian centered at $x$ with squared length
parameter $1-e^{-2L}$. Since $|x|\leq2s^{-5}$, all but $o(1)$ of
its mass has $|\log|y||\leq B$. The deficit elsewhere is nonnegative.
The starting value is within $O(s^{20})$ of the initial maximum,
which proves \eqref{eq:plane-growth-step}.
\end{proof}

\begin{proof}[Proof of \cref{thm:plane}]
The increase in \cref{lem:increase} compensates for the decay of the
normalizing factor. By \cref{lem:irregular}, the exceptional blocks
are too short to reverse this effect.
At $t=-B$ all sites are within $e^{-B}$ of one another in units
of the smoothing length. Evaluating at a site and using the same
smooth-density gradient bound as above gives
\[
 M_0\geq M_{-B}\geq e^{-sB}
 \big(T\Gamma(1-s/2)-O(ne^{-B})\big).
\]
Since $e^{-sB}\Gamma(1-s/2)\geq1-2sB$, $a=1000sB$ and $T\geq2$,
this yields
$Z_0\geq1+b/3$ by \eqref{eq:plane-g}. On every block
$Z_{t+L}\geq e^{-sL}Z_t$, with the improvement $1.5sL e^{-sL}$
on regular blocks starting above $1+b/5$. While $Z_t$ stays
between $1+b/5$ and $1+b/3$, regular blocks therefore gain at
least $sL/4$ and irregular blocks lose at most $2sL$. Entry from
above can cost only $O(sL)$. No downward crossing of this band
is possible, since every stretch of $\lfloor1/(sL)\rfloor$
blocks has positive net gain within the band, and any shorter
stretch loses at most $o(b)$ by the irregular length estimate.
But $\limsup_{t\to\infty} Z_t\leq1+O(s)$.
Indeed the sites are distinct, so at most one site is within a
third of the least pair distance of any evaluation point. Its
scaled contribution is at most $\Gamma(1-s/2)$ by radial decrease,
and the others tend uniformly to zero in scaled units away from
their centers. This contradiction proves \eqref{eq:plane-profile}
in the full range. Apply the case $T=2$ on all even subsets to
contradict the choice of $N$. This proves \cref{thm:plane}.
\end{proof}

\section{Consequences and questions}
\begin{proof}[Proof of \cref{thm:rates}]
The bipartite metric and \cref{cor:metric-order} give the first
formula. The dimension-free bounds follow from
\cref{cor:euclidean-size,thm:poisson-descent}. The planar bounds
follow from \cref{thm:plane,thm:circular-backbone}.
\end{proof}

At $s=0$ a bisection gains one unit over a cut of charge two.
The three growth rates measure how large a configuration must be
before geometric variation can overcome this advantage. In arbitrary
metrics the endpoint analysis also identifies the ties. In Euclidean
spaces even the order of the minimum leaves questions open.

\paragraph{Quadratic growth and its constant.}
Does $s^2 K_{\min}^{\rm E}(s)$ stay bounded away from zero?
In Section~5 the path costs $O(\sqrt n\log B)$ per batch.
The gain comparison must absorb $s$ times this cost. Reaching
the quadratic scale by this argument would require control on the
scale of $\sqrt n$ and corresponding control of the other errors.
Even a positive lower bound would leave the leading constant open.
The simplex construction gives $\limsup s^2 K_{\min}^{\rm E}(s)\leq4$.
Can varying the cross distances improve this constant?

\paragraph{Polynomial size in the plane.}
Is $K_{\min}^{(2)}(s)$ bounded above by a polynomial in $1/s$?
By \cref{thm:alternating-backbone-growth}, a smallest failure of
polynomial size would need at least order
$(s\log(1/s))^{-1/2}$ exceptional sites in any representation by
alternation on a line or circle. Indeed, orient the winning cut
to have charge two. No reversal of charge one improves it, so
the theorem applies with $\log n=O(\log(1/s))$.
For a stronger lower bound, \cref{lem:linear} controls the integral
of $W_F$ over all components. Can one isolate the contribution
near a maximum of $U_t$?

\paragraph{Fixed dimension and extremizers.}
For each fixed $d\geq3$, what is the growth rate in $\mathbb R^d$?
The nested partition argument is uniform in $d$, whereas the circular
mean of the logarithm in \cref{lem:increase} uses the plane.
A related question is whether near-minimal Euclidean failures must
resemble two simplices, or whether configurations with several
distinct distance scales can attain the same order.

\FloatBarrier
\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used Fable (Claude Code), Astra (OpenAI Codex) and
Deep Review (Google) to assist with mathematical exploration,
manuscript revision and verification code. The author reviewed
and edited the work and takes full responsibility for its content.
\subsection*{Competing interests}
The author declares no conflict of interest.
\subsection*{Data and code availability}
The arguments are analytical. They require no computational
certificates or external datasets.

\end{document}